\documentclass[a4paper,11pt]{article}
\newcommand{\AuthorName}{Márton Hraboczki}
\newcommand{\PaperDate}{January 1, 2027}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{enumitem,fancyhdr,xcolor,booktabs,array,tabularx}
\usepackage{tikz}
\usepackage{titlesec}
\usepackage{etoolbox}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\definecolor{ink}{gray}{.34}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\setlist{itemsep=2.5pt,topsep=5pt,parsep=0pt,leftmargin=2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\newtheoremstyle{main}{.78\baselineskip}{.55\baselineskip}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\newtheoremstyle{defn}{.78\baselineskip}{.55\baselineskip}{}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\theoremstyle{main}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{defn}
\newtheorem{defn}[thm]{Definition}

\newtheorem{openq}[thm]{Open Question}
\newtheorem{ex}[thm]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}

\newcommand{\RCA}{\mathsf{RCA}_0}
\newcommand{\ACA}{\mathsf{ACA}_0}
\newcommand{\WKL}{\mathsf{WKL}_0}
\newcommand{\PA}{\mathsf{PA}}
\newcommand{\RT}{\mathsf{RT}^2_2}
\newcommand{\ISI}{\mathsf{I}\Sigma^0_2}
\newcommand{\Base}{\mathsf{B}}
\newcommand{\ST}{\Pi^0_2\text{-}\mathsf{TI}^{\star}}
\newcommand{\TI}{\mathsf{TI}}
\newcommand{\WO}{\mathsf{WO}}
\newcommand{\DL}[1]{\mathsf{Dil}(D_{#1})}
\newcommand{\Dil}{\mathsf{Dil}}
\newcommand{\LO}{\mathsf{LO}}

\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\seq}[1]{\langle #1\rangle}

\newcommand{\cA}{\mathcal A}

\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}

\newcommand{\RCApa}{\RCA+\PA}
\newcommand{\RTP}{\WKL+\RT+\PA}

\newcommand{\sect}[1]{\medskip\par\noindent\textbf{#1}\enspace}

\newcommand{\Emb}{\mathsf{Emb}_{\Delta^0_2}}

\newcommand{\Lab}{\mathsf{lab}}

\newcommand{\COH}{\mathsf{COH}}

\newcommand{\SRT}{\mathsf{SRT}^2_2}

\newcommand{\mscinfo}[2]{\par\medskip\noindent{\small \emph{MSC 2020.} #1.\par\noindent\emph{Keywords.} #2.\par}\medskip}
\newcommand{\BS}{\mathsf{B}\Sigma^0_2}
\newcommand{\cB}{\mathsf{B}^{-}}
\newcommand{\Tr}{\mathsf{Tr}}
\newcommand{\Trf}{\mathsf{Tr}_{\rm fin}}
\newcommand{\Tot}{\mathsf{Tot}}
\newcommand{\R}{\mathsf R}
\newcommand{\W}{\mathsf W}
\newcommand{\Wp}{\mathsf W^{-}}
\newcommand{\E}{\mathsf E}
\newcommand{\OO}{\Omega}

\newcommand{\cR}{\mathcal R}
\newcommand{\limOrd}{\varepsilon_0}

\newcommand{\join}{\oplus}
\newcommand{\ns}{\mathbin{\#}}

\newcommand{\PAy}{\mathsf{PA}(Y)}

\newcommand{\Def}{\mathsf{Def}}
\newcommand{\shortname}{Slow transfinite induction and dilators}
\hypersetup{pdftitle={Slow transfinite induction and dilators below arithmetical comprehension},pdfauthor={\AuthorName},bookmarksnumbered=true,bookmarksopen=false}
\definecolor{accent}{RGB}{19,75,93}
\definecolor{pale}{RGB}{237,244,246}

\newcommand{\heading}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\newcommand{\compactmap}{%
 \begingroup\hypersetup{linkcolor=black}\fontsize{10}{11.4}\selectfont\setcounter{tocdepth}{1}
 \par\medskip
 \begin{center}\normalsize\scshape Contents\end{center}
 \tableofsections
 \endgroup\clearpage}
\makeatletter
\renewcommand{\numberline}[1]{\hb@xt@\@tempdima{\hb@xt@1.45em{\hss\if\relax\detokenize{#1}\relax\else #1.\fi}\hfil}}
\newcommand{\tableofsections}{\@starttoc{toc}}
\renewcommand*\l@part[2]{\par\addpenalty{-300}\vskip.52em\noindent{\bfseries #1}\par\nopagebreak}
\renewcommand*\l@section[2]{\par\begingroup\parindent=0pt\parfillskip=0pt\leavevmode\@tempdima=2.25em #1\nobreak\hfill\nobreak\hb@xt@1.55em{\hss #2}\par\endgroup}
\makeatother
\definecolor{linkink}{HTML}{174965}
\hypersetup{colorlinks=true,allcolors=linkink}
\fancypagestyle{paper}{\fancyhf{}%
  \fancyhead[C]{\scriptsize\shortname}\fancyfoot[C]{\thepage}}
\titleformat{\section}{\fontsize{14.8}{18}\selectfont\bfseries\raggedright}{\thesection.}{.5em}{}
\titleformat{\subsection}{\fontsize{13}{16}\selectfont\bfseries\raggedright}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{31pt plus 4pt minus 3pt}{12pt plus 2pt}
\titlespacing*{\subsection}{0pt}{24pt plus 3pt minus 2pt}{8pt}
\definecolor{accent}{HTML}{174965}
\author{\AuthorName}
\date{\PaperDate}
\makeatletter
\renewcommand{\maketitle}{\par\thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}\vskip 10pt
  {\large\@author\par}\vskip 4pt
  {\normalsize\@date\par}\endgroup\vskip 14pt}
\makeatother
\definecolor{linkink}{HTML}{174965}
\hypersetup{colorlinks=true,allcolors=linkink}
\fancypagestyle{paper}{\fancyhf{}%
  \fancyhead[C]{\scriptsize\shortname}\fancyfoot[C]{\thepage}}
\titleformat{\section}{\fontsize{14.8}{18}\selectfont\bfseries\raggedright}{\thesection.}{.5em}{}
\titleformat{\subsection}{\fontsize{13}{16}\selectfont\bfseries\raggedright}{\thesubsection.}{.5em}{}
\author{\AuthorName}
\date{\PaperDate}
\makeatletter
\renewcommand{\maketitle}{\par\thispagestyle{plain}%
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}\vskip 10pt
  {\large\@author\par}\vskip 4pt
  {\normalsize\@date\par}\endgroup\vskip 14pt}
\makeatother
\newcommand{\aistatement}{\par\addvspace{12pt}\begingroup
\linespread{1}\fontsize{11.75}{14.5}\selectfont
\noindent\textbf{AI disclosure}\par\nobreak\vspace{3pt}\noindent
The proofs and the manuscript were developed using GPT-6.3. Claude was used for\\
critical review and local corrections.\par\endgroup\vspace{5pt}}
\titleformat{\section}{\normalfont\large\bfseries}{\thesection.}{.68em}{}
\titleformat{\subsection}{\normalfont\normalsize\bfseries}{\thesubsection.}{.7em}{}
\titlespacing*{\section}{0pt}{2.4ex plus .6ex minus .3ex}{1.2ex}
\titlespacing*{\subsection}{0pt}{2.1ex plus .5ex minus .3ex}{.85ex}
\renewcommand{\abstractname}{Abstract}
\renewenvironment{abstract}
  {\par\addvspace{12pt}\normalfont\normalsize
   \noindent\textbf{\abstractname}\par\nobreak\vspace{5pt}\noindent\ignorespaces}
  {\par}
\AtBeginEnvironment{thebibliography}{\raggedright}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{17.2}{20.8}\selectfont\bfseries Slow transfinite induction and dilators\\[.12em] below arithmetical comprehension\par}
\vspace{9pt}
{\large\AuthorName\par}
\end{center}
\begin{abstract}
How much induction remains when well-foundedness is assumed
for the binary power of an order rather than for the order itself?
Over $\RCA$, slow transfinite $\Pi^0_2$ induction is equivalent to
the assertion that Freund's $D_{\Q}$ is a dilator and to the existence
of a linear order $L$ for which $D_L$ is a dilator. It is strictly
weaker than $\ACA$ and $\Pi^1_1$-conservative over $\RCA+\ISI$.
We characterize its computational content by enumerating at most
$2^n$ guesses for the limit of column $n$ of a convergent array.
Above every real we separate this enumeration principle from
weak K\"onig's lemma and Ramsey's theorem for pairs in both directions
using $\omega$-models. A characterization by limiting priority
orders yields a conservation theorem for positive dilator statements.
These results answer Questions 3.15 and 4.6 of Freund.
\end{abstract}
\aistatement
\mscinfo{Primary 03B30, 03F15. Secondary 03D30, 03D28}{reverse mathematics, dilators, transfinite induction, traces, Ramsey's theorem}

\compactmap
\section{The questions and the answers}\label{X:intro}

A descending sequence of finite words can stabilize at each position
without its limiting word being present in a model of recursive
comprehension. The gap between those two assertions determines the
strength of a family of well-ordering principles introduced by Freund
\cite{F}. The minimum strength is attained for the rationals.
Its computational content can be expressed using finite lists of
guesses for limits.

\heading{Slow induction and the order of priorities}
Ordinary transfinite $\Pi^0_2$ induction along all well-orders yields
arithmetical comprehension over $\RCA$ \cite[Section 1]{F}.
Freund strengthens the premise by asking that a binary power of the
order be well-founded. The distinction matters because the
preservation of well-foundedness by that power already implies
arithmetical comprehension.

For a countable linear order $X$, write $\WO(X)$ for the assertion that
there is no infinite strictly descending sequence in $X$. The sequences
quantified over here belong to the second-order part of the ambient
model. Order finite subsets of $X$ by the largest element of their
symmetric difference, placing the set that contains this element last.
The resulting order is $2^X$. In the notation of Freund
\cite[Definition 1.1]{F}, slow induction is the principle
\[
  \ST\quad\colon\qquad
  \forall X\in\LO\ \big(\WO(2^X)\ \longrightarrow\ \TI_{\Pi^0_2}(X)\big).
\]
Here induction on $X$ asserts that every progressive $\Pi^0_2$ formula
holds everywhere on $X$. Number and set parameters are allowed.
Use the ordinary prenex forms with bounded matrix and the corresponding
universal formulas when treating a scheme as a sentence.
Put $\Base=\RCA+\ISI$.

\begin{defn}[The priority order]\label{X:DL}

Let $L$ be a linear order with domain $\N$. We use the following
coordinates for Freund's $D_L(A)$. A term of length $n$ is an embedding
$u:L\res n\to A$, written as the word $(u(0),\ldots,u(n-1))$.
Compare words lexicographically in this displayed order, with a proper
prefix smaller. Sorting the range and undoing the sorting by the
priority permutation gives precisely \cite[Definition 3.1]{F}. Write
\[
   P_L=\DL L\quad\text{for}\quad
   \forall A\in\LO\ \big(\WO(A)\longrightarrow\WO(D_L(A))\big).
\]

\end{defn}

For $\Q$ fix any standard computable presentation of the countable
dense order without endpoints.

\begin{thm}[Rational case]\label{S:th:main}
Over $\RCA$ the following are equivalent.
\begin{enumerate}
\item $\ST$.
\item $\DL{\Q}$.
\item $\exists L\,\DL L$, where $L$ ranges over orders on $\N$.
\item $\ISI$ and the assertion that no well-order admits a
$\Delta^0_2$ embedding of $\Q$.
\end{enumerate}
This theory is $\Pi^1_1$-conservative over $\Base$. Above any real $Z$
there is an $\omega$-model of the theory containing $Z$ and omitting
$Z'$. In particular it is strictly weaker than $\ACA$.
\end{thm}

This answers the existential and rational parts of
\cite[Question 3.15]{F} and both parts of \cite[Question 4.6(b)]{F}.
The implication (iii)$\Rightarrow$(i) is Freund's Corollary 3.10.
Its proof uses Uftring's effective transfinite recursion theorem
\cite[Theorem 5]{U}. The new direction uses
a reduction from limit embeddings of the rationals to descents in
binary powers. Section~\ref{S:sec:direct} also gives an alternative
verification of the known direction. There is a formulation with
no orders at all. By Theorem~\ref{S:th:trace}, over $\Base$ it suffices
to enumerate at most $2^n$ guesses for the final value of each
eventually constant column $n$ of a given array, with at least one
correct guess per column.

Put $\BS=\mathsf{B}\Sigma^0_2$ with set parameters, and let
$\cB=\RCA+\BS$. A list in the next theorem is enumerated over
time. It need not come with a stage at which it is known to be
complete. This detail affects the strength of the assertion.
\begin{thm}[Limits with finite lists]\label{S:th:introT}
Let $\Tr$ assert that for each array $(f_s(n))$ of natural numbers
with eventually constant columns one can enumerate at most $2^n$
values for each $n$, including its limit. Over $\RCA$,
\[
   \ST\ \longleftrightarrow\ (\ISI\land\Tr),
   \qquad \Tr\ \longrightarrow\ \BS .
\]
Moreover $\WKL+\COH+\Tr$ is $\Pi^1_1$-conservative over $\cB$,
where $\COH$ denotes cohesiveness. In particular
\[
  \cB\ <\ \RCA+\Tr\ <\ \RCA+\ST\ <\ \ACA .
\]
\end{thm}

\subsection{Separation and conservation for Ramsey's theorem}

We write $\RT$ for Ramsey's theorem for pairs and two colours.
In a second-order theory, $\PA$ specifies full arithmetical induction
with set parameters. It need not provide the sets defined by those
formulas. For the next two statements put

\[
  \R=\RCApa,\qquad \W=\RTP,\qquad
  \Wp=\W+\neg(\ST).
\]

\begin{thm}[Expansion]\label{B:th:exp}
Let $(M,Y)$ be a countable model of $\PAy$, with full induction
in the language with $Y$. There is a family $\cS$ of subsets of $M$
with
\[
       Y\in\cS\subseteq\Def(M,Y),\qquad (M,\cS)\models\Wp ,
\]
where definability allows number parameters. In particular for every
real $Y$ there is an $\omega$-model of $\W$ containing $Y$ in which
slow induction fails.
\end{thm}

\begin{thm}[Positive conservation]\label{B:th:cons}
Both $\W$ and $\Wp$ are conservative over $\R$ for statements that a
given computable predilator is a dilator. More generally, the
conservation holds for formulas built from arithmetic predicates
and positive occurrences of $\Dil(D)$ by finite conjunction, finite
disjunction and universal quantification over numbers or sets.
Here $\Dil(D)$ includes the arithmetic requirement that $D$ code a
predilator. In particular for every arithmetical $\varphi(D,U)$
the assertion
\begin{equation}\label{B:eq:guard}
       \forall D,U\ \big(\varphi(D,U)\longrightarrow\Dil(D)\big)
\end{equation}
transfers from $\Wp$ to $\R$. Universal number parameters are allowed.
\end{thm}

These theorems answer parts (a) and (c) of
\cite[Question 4.6]{F}. Freund proved nonderivability of slow
induction over $\W$ using a reflection argument and conservation of
well-foundedness at $\limOrd$
\cite[Corollary 4.4]{F}, \cite[Theorem 1.6]{LPY}. Question (a)
asks for countermodels above every real. The construction below treats standard
and nonstandard numbers together. It uses cohesiveness, the
infinite pigeonhole principle and a two-sided finite extension
argument. For related uses of Scott sets and disjunctive
requirements see \cite{MP,LPY}.

\begin{cor}[Separation above every real]\label{X:separate}
For each real $Y$ there are $\omega$-models of $\RCA$ containing $Y$
with the following properties. In the table $+$ means that the
principle holds and $-$ that it fails.
\[
 \begin{array}{c@{\qquad}cc@{\qquad}ccc}
 \toprule
 & \ST & \Tr & \WKL & \SRT & \RT\\
 \midrule
 \mathcal M_0 & + & + & - & - & -\\
 \mathcal M_1 & - & - & + & + & +\\
 \bottomrule
 \end{array}
\]
In particular, each of the first two principles is incomparable with
each of the last three even for consequence on a cone of $\omega$-models.
\end{cor}
\begin{proof}
Here $\SRT$ denotes the restriction to colourings for which each row
is eventually constant. Corollary~\ref{S:cor:dnr} gives the first
model and Theorem~\ref{B:th:exp} gives the second. In every
$\omega$-model, $\ISI$ holds with all available parameters. Thus
Theorem~\ref{S:th:introT} identifies the first two columns.
A proposed base for a cone in the sense of \cite[Definition 1.2]{F}
can itself be used as $Y$.
\end{proof}

\heading{Organization of the proof}
Sections~\ref{S:sec:lim}--\ref{S:sec:conserv} prove
Theorem~\ref{S:th:main} without the Ramsey construction.
Theorem~\ref{J:th:general} treats arbitrary priority orders.
The rational case uses the order of dyadic fractions, and its
conservation proof uses nested intervals in the rationals.
Sections~\ref{S:sec:uniform} and~\ref{S:sec:low} separate the
contribution of induction from that of the lists. In particular
the two identical columns of Corollary~\ref{X:separate} become
distinct when nonstandard numbers are admitted.

Sections~\ref{B:sec:rank}--\ref{B:sec:failure} construct the second
model by preserving a single limit that escapes all the proposed
lists. The construction works over models of $\PA$ with a predicate.
Section~\ref{B:sec:thread} gives the independent structural test for
predilators and combines it with the expansion to prove
Theorem~\ref{B:th:cons}. The two uses of the word \emph{trace}
are distinct. A trace of a limit lists numerical guesses. A trace
element of a predilator is a constructor of full support.

\section{Limit embeddings and true stages}\label{S:sec:lim}

\begin{defn}[Limit embedding]
Write $\Emb(L,A)$ if there is a coded array $e_s(i)$ of natural numbers,
eventually constant in $s$ for each $i$, whose pointwise limit is an
order embedding $L\to A$. This is an assertion about an array.
The limit function need not exist as a set.
\end{defn}
Over $\Base$ this is
equivalent to definability of the graph of an embedding by a
$\Delta^0_2$ formula with parameters. Indeed, for a total functional
$\Sigma^0_2$ definition $\exists u\,\forall v\,R(i,a,u,v)$, take the
least pair $(a,u)$ of code at most $s$ passing all tests $v<s$, with
a default value when needed. The least successful pair eventually
wins, by bounding the failures of all earlier pairs. Conversely the
eventual value has a $\Sigma^0_2$ definition, and totality and
uniqueness give the complementary definition. Composition is allowed.
For a fixed input the inner approximation stabilizes first, and the
outer one then stabilizes at this value.

We will use two facts from \cite[Lemma 4.1]{F}. First, $\ST$ implies
$\ISI$ by taking $X=\omega$. Second, over $\Base$ it says precisely
that whenever $\WO(2^X)$ holds there is no $\Delta^0_2$ descent in $X$.
In one direction induction applies to the assertion that a given point
lies below every member of the proposed descent. In the other direction
one follows counterexamples to a progressive formula, choosing at each
step the least pair consisting of a smaller counterexample and a
witness to its $\Sigma^0_2$ definition. The least pair is selected
using a $\Pi^0_1$ test, and $\ISI$ gives finite runs of every length.
All limits in the following two sections are used in this definitional sense.

\begin{lem}[Stabilization]\label{S:lem:stable}
In $\Base$, if $\WO(A)$ and $D_L(A)$ has a descending sequence, then
$\Emb(L,A)$.
\end{lem}
\begin{proof}
Let $u_s$ descend. For each $i$ there is a stage after which all words
have length at least $i$ and agree on their first $i$ entries. This
is a $\Sigma^0_2$ assertion in $i$. Given a tail for $i$, no word on
that tail can have length exactly $i$, since its successor would have
to be smaller with the same prefix. The entries in position $i$
are nonincreasing there and must stabilize. Otherwise a successive
search for strict drops gives a coded descent in $A$. This proves the
induction step. Reading position $i$ with a default when undefined
gives the required array. Two limit entries are compared on a common
tail.
\end{proof}

\subsection{A tree recording the last change}

The following construction refines the rightmost path used in the proof
of \cite[Proposition 1.4]{F}. Let $b_s(i)$ be any coded array with
eventually constant columns. A change stage in column $i$ is $0$ by convention, or a stage $t>0$
with $b_t(i)\ne b_{t-1}(i)$. Let $K_i$ denote the last change stage, which
exists by stabilization. The relation $t=K_i$ is $\Pi^0_1$ and total
functional. Let $T$ consist of the finite sequences $\sigma$ of
change stages satisfying
\begin{equation}\label{S:eq:changes}
 \forall i<|\sigma|\ \forall u\
 \big(\sigma(i)<u<|\sigma|\ \longrightarrow\
          b_u(i)=b_{\sigma(i)}(i)\big).
\end{equation}
This is a coded tree. There is deliberately no bound
$\sigma(i)<|\sigma|$. Call
$t_i=(K_0,\ldots,K_i)$ the true node of level $i$ and label each
nonempty node by $\Lab(\sigma)=|\sigma|-1$. A prefix of length $d$
is true if its entries equal the corresponding last change stages.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
 real/.style={draw=accent,rounded corners=2pt,fill=pale,inner xsep=7pt,inner ysep=3pt},
 bad/.style={draw=black!48,rounded corners=2pt,inner xsep=7pt,inner ysep=3pt}]
\node[real] (r) at (0,0) {$\langle\,\rangle$};
\node[bad] (b1) at (-1.85,-.95) {$\langle0\rangle$};
\node[bad] (b2) at (-1.85,-1.92) {$\langle0,0\rangle$};
\node[real] (g1) at (1.45,-.95) {$\langle2\rangle$};
\node[real] (g2) at (1.45,-1.92) {$\langle2,0\rangle$};
\node[real] (g3) at (1.45,-2.89) {$\langle2,0,1\rangle$};
\draw[dashed,black!55] (r)--(b1) (b1)--(b2);
\draw[accent,line width=.9pt] (r)--(g1) (g1)--(g2) (g2)--(g3) (g3)--++(0,-.57);
\node[anchor=west,text=accent] at (2.68,-.95) {$t_0$};
\node[anchor=west,text=accent] at (2.68,-1.92) {$t_1$};
\node[anchor=west,text=accent] at (2.68,-2.89) {$t_2$};
\node[font=\footnotesize,anchor=north,align=center,text=black!75] at (-1.85,-2.34) {no extension\\of length $3$};
\node[anchor=west] at (4.25,-1.55) {$\begin{array}{c@{\quad}ccc}
  \toprule s&b_s(0)&b_s(1)&b_s(2)\\\midrule
  0&0&0&0\\1&0&0&1\\2&1&0&1\\3&1&0&1\\\bottomrule
\end{array}$};
\end{tikzpicture}
\caption{A tree of last changes. The rows stay constant after stage
$2$. At length $2$ the test in \eqref{S:eq:changes} has not yet
seen the change in column $0$ at stage $2$. At length $3$ it
has. Solid edges lead to true nodes.}\label{X:tree}
\end{figure}
Figure~\ref{X:tree} illustrates both features of the definition. The
first true guess can exceed the current length. A false guess can
survive at several lengths, but its eventual refutation bounds every
one of its extensions.

\begin{lem}[Bounds on early errors]\label{S:lem:error}
In $\cB$, each $t_i$ exists as a finite code, uniformly
$\Delta^0_2$ in $i$. For each $h$, nodes of level at most $h$ and
nodes whose first wrong guess has index at most $h$ form a bounded
family of codes.
\end{lem}
\begin{proof}
$\Sigma^0_2$ bounding gives one stabilization bound for the columns
through $h$. Searching up to that bound gives all the corresponding
last change stages. If the first mistake is at $i\le h$, then
$\sigma(i)<K_i$. A change occurs after $\sigma(i)$ and by $K_i$, so
\eqref{S:eq:changes} gives $|\sigma|\le K_i$. Bound the change stages again,
now in all columns up to the resulting length bound. Standard sequence
coding gives a bound for the nodes. This argument also bounds all nodes
of any fixed bounded height.
\end{proof}

\subsection{How to use a projection that is not a set}

\begin{lem}[Upper estimates]\label{S:lem:upper}
Work in $\cB$. Let $a_n$ be definable values in a linear order $A$ that satisfy
\[
  a_{n+1}\le_A a_n,\qquad
  \forall n\ \exists m>n\ (a_m<_A a_n).
\]
If a coded array $v(n,s)$ in $A$ satisfies $a_n\le_A v(n,s)$ for all
$s$ and eventually equals $a_n$ for each $n$, then $A$ has a coded
descent.
\end{lem}
\begin{proof}
Start with $v(0,0)$. After choosing $v(n,s)$, search for any pair
$(m,r)$ with $m>n$ and $v(m,r)<_A v(n,s)$. A strict drop of the true
values followed by stabilization at $m$ witnesses termination.
The search uses only coded data. Existence of finite runs follows by
$\Sigma^0_1$ induction, and the graph is given by recursive comprehension.
\end{proof}

Suppose a linear order $B$ has a coded descent $x_0>x_1>\cdots$.
A useful sufficient condition for the two inequalities is a monotone
projection $p$ on $B$ for which
\begin{equation}\label{S:eq:fiber}
  \{y\le_B x:p(y)=p(x)\}\ \text{has bounded codes for each }x.
\end{equation}
Along a descent the projection must then drop again after any given
index. We may take $a_n$ to be an order-preserving relabelling of
$p(x_n)$. Bounded codes suffice even in nonstandard models, by the
finite pigeonhole principle. We will not form the graph of $p$ by
comprehension.

\section{Arbitrary priority orders}\label{J:sec:any}

\begin{thm}[Limit characterization]\label{J:th:general}
Over $\RCA$, for every linear order $L$ on $\N$,
\[
 \DL L\quad\longleftrightarrow\quad
 \ISI\ \land\ \forall A\in\LO\ \big(\Emb(L,A)\to\neg\WO(A)\big).
\]
In particular, given $\Emb(L,K)$, the implication
$\DL L\to\DL K$ holds.
\end{thm}

The direction from right to left follows from Lemma~\ref{S:lem:stable}.
For the converse we need a way to turn a limit embedding of $L$ into
a descent in a $D_L$-order. Two separate choices are important. We
put wrong branches to the left of correct ones so that they can be
removed from an upper estimate. To make changes of branch produce
a lexicographic \emph{decrease}, we record a change one coordinate
earlier.

\begin{ex}[A priority that is not numerical]
Suppose $1<_L2<_L0$ on the first three indices.
A word $(7,2,5)$ is a legal embedding into the naturals. The
word $(6,3,4)$ is smaller because the first numerical argument
has image $6$ instead of $7$. A change in the guess at argument
$2$ need not lower that image or either of the other images.
The auxiliary coordinate at argument $1$ in Lemma~\ref{J:lem:cost}
will decrease before the new image of $2$ can be compared.
\end{ex}

\subsection{Putting the nodes in the prescribed order}

Use the tree of change stages of any stabilizing $b_s(i)$. Denote by $X_L$ its
nonempty nodes with the following comparison. The label of a node of
length $j+1$ is $j$, ordered by $L$.
\begin{enumerate}
\item Two distinct comparable nodes under extension are ordered by
their labels in $L$.
\item For incomparable nodes let $d$ be the length of their common
prefix. Locate their labels in the gaps of the finite order
$L\res d$. Order different gaps in the obvious way. Within the same
gap compare the two entries at index $d$, in numerical order.
\end{enumerate}
The gaps include the two outer ones and there is a single gap if
$d=0$. This comparison is recursive in the displayed data. To verify
linearity, restrict to a finite prefix-closed tree. At a prefix of
length $d$, the ancestors with labels $0,\ldots,d-1$ delimit the
gaps. In each gap concatenate the portions of the child subtrees
in increasing order of the next entry. Within a child put its node
at the position prescribed by label $d$, thereby subdividing its gap,
and continue recursively, restricting to the original gap. Equivalently,
for three nodes with a common stem, first compare the gaps, then the
child indices inside a gap. Comparisons still tied occur in one child
and use a longer stem. An endpoint on the stem is compared by its
position among the gaps. Induction on the remaining finite height
proves transitivity. Every triple lies in such a finite tree.

The true nodes $t_i$ give a limit embedding of $L$ into $X_L$.
Adjoin a formal least element $\bot$ to $L$. For $\sigma$ of label $j$
and longest true prefix of length $d$, define
\[
 p(\sigma)=\max_{1+L}\big(\{\bot\}\cup
              \{i<d:i\le_L j\}\big).
\]
If $\sigma$ is true this is $j$. For a false node it is the lower
endpoint of its gap at the first incorrect guess.

\begin{lem}[Projection onto the true nodes]\label{J:lem:proj}
In $\Base$, $p$ is monotone and satisfies \eqref{S:eq:fiber}. Whenever
$p(\sigma)\ne\bot$ we have $p(\sigma)\le_L\Lab(\sigma)$.
\end{lem}
\begin{proof}
The key identity is
\begin{equation}\label{J:eq:identity}
       t_i\le_{X_L}\sigma\quad\longleftrightarrow\quad
                         i\le_{1+L}p(\sigma).
\end{equation}
It is immediate on the true path and for $i<d$. For a false
$\sigma$ and $i\ge d$, the node $t_i$ goes to the right at index $d$.
It can lie below $\sigma$ only in a strictly earlier gap. This happens
exactly when its label is below the lower endpoint of the gap of
$\sigma$. This proves the identity and hence monotonicity.

A true node is least in its fiber by \eqref{J:eq:identity}. Now let
$\sigma$ first err at $d$. A node below it in the same fiber is either
a true ancestor or first errs at an index at most $d$. Indeed a node
continuing correctly through $d$ would follow the right child in
the same gap, or lie in a gap separated by a true ancestor. The former
puts it above $\sigma$ and the latter changes the projection.
Lemma~\ref{S:lem:error} bounds the possible nodes. The last inequality
follows from the definition.
\end{proof}

\begin{lem}[Transfer of descents]\label{J:lem:trans}
Suppose $b_s(i)=e_s(i)$ witnesses $\Emb(L,A)$. In $\Base$, a descent
in $X_L$ yields a descent in $A$.
\end{lem}
\begin{proof}
Use a default point of $A$ to make all guesses lie in $A$, and extend
the limit map by $e(\bot)=\bot$ into $1+A$. For a node $\sigma$ of
label $j$, retain the longest prefix for which no change stage has been
superseded by stage $s$. Take the maximum in $1+A$ of the bottom
element and the values
\[
           e_{\sigma(i)}(i)
       \quad\text{for retained indices }i\text{ with }i\le_L j .
\]
This is at least $e(p(\sigma))$, since the true prefix is retained
and each of its entries is evaluated correctly. Eventually just the
true prefix remains. Apply Lemmas~\ref{J:lem:proj} and~\ref{S:lem:upper}.
A strict infinite descent in $1+A$ cannot visit the least element.
\end{proof}

\subsection{Paying for a change at the preceding position}

\begin{lem}[Recording a change one position earlier]\label{J:lem:cost}
For any array with stabilizing columns, in $\Base$ there is a coded well-order
$B$ such that $D_L(B\cdot X_L)$ has a coded infinite descent.
\end{lem}
\begin{proof}
In block $j$ of $B$ put the change stages of column $j+1$ in reverse
numerical order, with an additional element $\top_j$ above them.
Order the blocks by increasing $j$. A descending sequence would
eventually stay in one block, which is bounded in size by stabilization
of that one column. Thus $\WO(B)$. No sequence of block sizes is needed.

Let $k_s(i)$ be the most recent change stage at $i$ through stage $s$. The
word $(k_s(0),\ldots,k_s(s))$ is a node by \eqref{S:eq:changes}.
Write $\sigma_{s,j}$ for its prefix of length $j+1$. The term $u_s$
of length $s+1$ is defined for $j\le s$ by
\[
 u_s(j)=\big(\sigma_{s,j},c_{s,j}\big),\qquad
 c_{s,j}=
 \begin{cases}
     (j,k_s(j+1))&j<s,\\
     \top_j&j=s .
 \end{cases}
\]
The node is the major coordinate in $B\cdot X_L$. The nodes within
one word lie on a common branch, so the term respects $L$.

Start at any stage after the last change of column $0$. If a previously used column changes between $s$ and $s+1$, let $i\le s$ be the first such
index. Then $i>0$. At position $i-1$ the node is unchanged while the
minor coordinate strictly decreases in its block.
All earlier positions agree. If no old column changes, position $s$
moves down from $\top_s$ to a change stage. In both cases
$u_{s+1}<u_s$. The starting stage is one number, whose existence
suffices for the coded tail.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{J:th:general}]
By \cite[Corollary 3.10 and Lemma 4.1]{F}, $\DL L$ gives $\ISI$.
If $\Emb(L,A)$ and $\WO(A)$, Lemma~\ref{J:lem:trans} gives $\WO(X_L)$.
The product of two well-orders is well-ordered in $\RCA$, by eventual
constancy of the major coordinate of any proposed descent.
Lemma~\ref{J:lem:cost} contradicts $\DL L$. The reverse direction was
noted above. Composing limit embeddings proves the last assertion.
\end{proof}

\begin{cor}\label{J:cor:isom}
If two presentations are mutually $\Delta^0_2$-embeddable, then
their dilator statements are equivalent over $\RCA$ with the
embeddings given by limit arrays.
\end{cor}
\begin{proof}
Apply the last assertion twice. The induction needed for composition
is available from the dilator statement on the relevant side.
\end{proof}

Every linear order on the numbers has a coded embedding in $\Q$
over $\RCA$. Insert successive points between their nearest
predecessor and successor in the finite image, using the unbounded
ends if needed. Theorem~\ref{J:th:general} therefore gives
$P_L\to P_{\Q}$ for each $L$. It remains to identify the strength
of this minimum.

\section{The rational case}\label{S:sec:q}

Let $H$ be the order of finite subsets of $\N$ in which $F<G$ when
the \emph{least} element of $F\mathbin{\triangle}G$ belongs to $G$.
This is the order of the dyadic numbers
$\sum_{i\in F}2^{-i-1}$, including zero and excluding one. It embeds
computably into $\Q$ and contains a computable copy of $\Q$, obtained
by omitting zero. The latter isomorphism follows by the ordinary
alternating finite extension construction for dense orders without
endpoints, available in $\RCA$.

\begin{prop}[Reduction to a binary power]\label{S:prop:binary}
Over $\cB$, if $\Emb(\Q,A)$ then there is a coded linear order $X$
with a $\Delta^0_2$ descent such that every coded descent in $2^X$
yields a coded descent in $A$.
\end{prop}
\begin{proof}
Compose with the displayed embedding of $H$ and let $e_s(F)$ approximate
the resulting embedding $e$. Fix a default point of $A$ and replace
guesses outside $A$ by this point. Use the tree construction with
\[
       b_s(i)=\seq{e_s(F):F\subseteq\{0,\ldots,i\}}.
\]
Every such finite table stabilizes by $\Sigma^0_2$ bounding.
Let $X$ be the Kleene--Brouwer order on the nonempty nodes of $T$,
with extensions smaller and incomparable nodes ordered by the first
different entry. Then $t_0>_X t_1>_X\cdots$ is the promised definable
descent.

Every false node lies below every true node. Indeed, relative to a
given true node, it either extends it or first differs from it at
a smaller entry. Moreover
the initial segment below a false node has bounded codes. Any node
there must make an error no later than its first error, so
Lemma~\ref{S:lem:error} applies.

For a word $w=(\sigma_0>_X\cdots>_X\sigma_{k-1})$ in $2^X$, its true
nodes form an initial part. Let $p(w)\in H$ be the set of their levels.
This projection is monotone, since any difference on the true final
segment of $X$ takes priority over all differences on false nodes.
For fixed $p(w)$, a word below $w$ with the same projection can use
only false nodes at most the largest false node of $w$. If there is
none, that word can only be $w$. This proves \eqref{S:eq:fiber}.

It remains to approximate $e(p(w))$ from above. Fix the single number
$e(\varnothing)$ as a parameter. At stage $s$ consider all nonempty
prefixes whose nodes are still possibly true, meaning that no change stage
in them has been superseded through stage $s$. Ignore prefixes with
levels not strictly increasing. For each remaining prefix ending in
$\sigma$ of level $i$, let $F$ be its set of levels and include the
candidate
\[
                      e_{\sigma(i)}(F).
\]
Take the $A$-maximum of all candidates and the fixed value
$e(\varnothing)$. The entire true prefix, when nonempty, always
contributes the correct value because its last change stage is $K_i$ for
the whole table through $i$. No guess can push the maximum below it.
Eventually all prefixes containing a false node are discarded.
The remaining candidates come from nested true prefixes and the
largest is exactly $e(p(w))$. Thus the maxima are coded upper
estimates. Lemma~\ref{S:lem:upper} applied to a descent in $2^X$ gives
the conclusion.
\end{proof}

\begin{ex}
If the true levels of a word are $0,3,5$, the projected number is
$1/2+1/16+1/64$. Even a very small erroneous value at the next node
cannot ruin the estimate. The prefix ending at level $5$ remains
eligible until the error is discovered, and afterwards as well.
Using only the longest eligible prefix would lose this protection.
\end{ex}

\begin{proof}[Proof of the equivalences in Theorem~\ref{S:th:main}]
Assume $\ST$. By Freund's Lemma 4.1 we may use $\Base$. If a well-order
$A$ admitted a limit embedding of $\Q$, Proposition~\ref{S:prop:binary}
would give $\WO(2^X)$ and a $\Delta^0_2$ descent in $X$, a contradiction.
This proves (iv). Lemma~\ref{S:lem:stable} now proves (ii), and (iii)
follows by taking $L=\Q$. Conversely, (iii) implies (ii) by
Theorem~\ref{J:th:general}. Freund's Corollary 3.10 proves (iii)$\Rightarrow$(i).
For clarity, that implication uses the embeddings
\[
                 (1+B)^X\ \longrightarrow\ D_L(B\cdot 2^X)
\]
for arbitrary $L$ from \cite[Proposition 3.9]{F}. If $2^X$ and $B$
are well-ordered, so is the product. Uftring's theorem in the form
\cite[Lemma 3.8]{F} gives $\TI_{\Pi^0_2}(X)$.
\end{proof}

The proof works for every presented dense order without endpoints.
More generally, if $L$ admits a limit embedding of $\Q$, then
$\ST$ entails $\DL L$ by composition and stabilization. The reverse
implication holds for every $L$ on $\N$.

\subsection{A direct check of the lower bound}\label{S:sec:direct}

Here is a separate verification over $\RCA$. It avoids assuming
$\ISI$ in a direction that has to derive it. The finite placement of
the exponents is Freund's \cite[Proposition 3.9]{F}. The change
stages below give a direct way to supply the coefficients.

\begin{prop}[Freund's lower bound, alternative proof]\label{S:prop:direct}
In $\RCA$, if $\TI_{\Pi^0_2}(X)$ fails, there is a coded well-order
$B$ such that $D_L(B\cdot 2^X)$ has a coded descent for every $L$.
\end{prop}
\begin{proof}
A failure gives a nonempty class of counterexamples in $X$ with
no least point, defined by $\exists u\,\forall v\,R(x,u,v)$ with
bounded matrix. Call $p=(x,u)$ valid if $x\in X$ and its universal
test holds. Write $x(p)=x$. Call a pair \emph{alive at $s$} if $x\in X$
and all tests through $s$ pass. Fix one valid $p_0$.

For each pair $p$ define the following discrete state $F_s(p)$.
A pair no longer alive has the permanent state dead. If $p$ is
alive, take as its state the least \emph{numerical code} $q\le s$
alive at $s$ with $x(q)<_X x(p)$, when one exists. If none exists
give it the state $\operatorname{wait}(s)$, with distinct waiting
states at distinct stages. Use disjoint tags for the three kinds
of state.

Every individual state sequence stabilizes. For a valid $p$, there
is a valid $q$ below it. Take the least code of such a $q$ by the
$\Pi^0_1$ least-number principle. All smaller eligible but invalid
codes are rejected by a common stage by $\Sigma^0_1$ bounding.
An invalid $p$ is eventually dead. Both principles used here are
available in $\RCA$.

Let $B$ be the sum, in numerical order of $p$, of the change stages
of $F_s(p)$, including stage zero, in reverse order within each
block. This is a coded order. A descending sequence would stabilize
on a block and then give unbounded change stages in it. Thus $\WO(B)$.
Let $c_s(p)$ denote its entry for the last change through $s$ in
block $p$.

At stage $s$ start at $p_0$ and follow the current states as long
as they are pair codes. The successive $X$-values strictly decrease,
and after the first step all codes are at most $s$. Thus the path
has at most $s+2$ points, is computable by bounded iteration and
ends in a waiting state. Write the path as $p_0,\ldots,p_k$ and
$x_i=x(p_i)$.

In numerical order $i=0,\ldots,k$ place points $\rho_i$ of $2^X$
as follows. If $j$ is the $L$-greatest earlier index below $i$ in
$L$, put $\rho_i=\rho_j\cup\{x_i\}$. If there is no such $j$, put
$\rho_i=\{x_i\}$. Since $x_i$ is below every previously used
exponent, this inserts $\rho_i$ strictly above its predecessor
when there is one, and strictly below every earlier point above it
in the desired order. The word
\[
                        i\longmapsto(\rho_i,c_s(p_i))
\]
therefore lies in $D_L(B\cdot 2^X)$, with $\rho_i$ the major
coordinate. Between $s$ and $s+1$ some state on the old path
changes, at latest the last waiting state. At the first such
position $i$ the new path still has the same $p_i$ and $\rho_i$,
while $c_{s+1}(p_i)$ is strictly smaller. All earlier entries
agree. This gives the required coded descent. If $\WO(2^X)$ also
holds, then the product is well-ordered, which proves the lower
bound.
\end{proof}

\section{Conservation and avoidance}\label{S:sec:conserv}

By the rational case, an instance to be solved over $\Base$ is a
linear order $A$ equipped with an approximation to an embedding
$e:\Q\to A$. A solution is a descent in $A$. The approximation permits
two different uses of density. A short argument suffices for
$\omega$-models. We give the additional details needed for induction
in nonstandard models separately.

For a sequence of nonempty sets $S_n\subseteq\N$, a \emph{selector}
is a function $g$ with $g(n)\in S_n$ for every $n$. The sequence may
be fixed externally. No effectiveness of membership is needed in the
next lemma.

\begin{lem}[Avoiding selectors]\label{S:lem:cone}
Suppose $A$ is $Z$-computable and contains a copy $E$ of $\Q$, with
no effectiveness assumption on $E$. If $(S_n)$ has no $Z$-computable
selector, there is a descent $G$ in $A$ such that $(S_n)$ has no
$(Z\oplus G)$-computable selector. In particular we may preserve
$C\not\le_T Z$ by taking $S_n=\{C(n)\}$.
\end{lem}
\begin{proof}
A condition is a finite nonempty descending sequence $\sigma$ and a
floor $a\in E$ such that some point of $E$ lies strictly between $a$
and the last entry of $\sigma$. Extend the sequence and only raise
the floor, allowing equality. Start with two suitably chosen points
of $E$. Arbitrarily long extensions exist by density.

For a functional $\Phi$, choose $b\in E$ above $a$ with another point
of $E$ between $b$ and the last entry. Search over all finite
descending extensions with last entry above $b$. This search only
needs $Z$ and the numbers $\sigma,b$. A convergent computation uses
only the finite information in the extension. If one such computation
returns a value outside $S_n$ on any input $n$, use that extension with the old
floor $a$. It is a condition because $b$ is still available in the
gap. Otherwise there must be an input with no convergent computation,
since taking the first answer found separately on each input would
give a $Z$-computable selector.
Raise the floor to $b$ to preserve divergence. Meeting all
functionals and all length requirements gives the assertion.
\end{proof}

\begin{cor}\label{S:cor:omegasep}
For all $C\not\le_T Z$ there is a countable $\omega$-model of
$\RCA+\ST$ containing $Z$ and omitting $C$.
\end{cor}
\begin{proof}
Starting at $Z$, construct an increasing sequence of degrees avoiding
$C$ by adjoining solutions using Lemma~\ref{S:lem:cone}. At each stage
schedule one order and one limit array computable from one of the
earlier reals. Skip invalid instances. Every pair of indices at every
earlier stage is eventually visited. Validity is arithmetical and the
construction here is external. The Turing ideal below the sequence
satisfies Theorem~\ref{S:th:main}(iv) and omits $C$. Use $C=Z'$ for
the strict separation. The upper bound follows from arithmetical
comprehension of the limit embedding.
\end{proof}

\begin{cor}[Two further separations]\label{S:cor:dnr}
For every real $Z$ there is an $\omega$-model of $\RCA+\ST$
containing $Z$ which fails both $\WKL$ and the stable version of
$\RT$.
\end{cor}
\begin{proof}
In the same iteration preserve the absence of a selector for
\[
          S_e=\{a:\Phi_e^Z(e)\text{ diverges or has value other than }a\}.
\]
Initially no selector exists by diagonalization. A path through the
$Z$-computable tree of binary strings disagreeing at each position
$e$ with any diagonal answer seen by the length of the string would
be a selector. The tree has nodes of every length. This rules out
weak K\"onig's lemma.

For the other failure, construct a $Z'$-computable binary colouring
$b$ of the numbers. At step $e$, if $\Phi_e^Z(e)$ is the code of
a set of $3e+2$ distinct numbers, assign opposite colours to two
as yet unassigned members. This is possible since at most $3e$
numbers were assigned earlier. Then assign $e$ colour zero if it
is still unassigned. The procedure fixes $b(e)$ by step $e$.
Take a $Z$-computable limiting approximation $b_s(x)$, obtained by
using the stage-$s$ jump approximation for the first $x+1$ steps
and bounding simulations by $s$. For fixed $x$, the finite true
computation stabilizes. The stable colouring $c(x,y)=b_y(x)$ for
$x<y$ belongs to the model. An infinite homogeneous set $H$ would
be monochromatic for $b$. Sending $e$ to the code of the first
$3e+2$ points of $H$ would give a selector in the model, a
contradiction.
\end{proof}

\subsection{Keeping induction in a countable model}
To preserve induction, it is enough to preserve least witnesses for
$\Sigma^0_2$ formulas with the new sequence as a predicate. We first
decide their universal parts. The useful feature of a rational
interval is that raising its lower endpoint is an alternative to
finding a finite extension. Either decision has low logical complexity.

\begin{thm}[Extension without new numbers]\label{S:th:preserve}
Every countable model of $\Base$ has an extension with the same
first-order part satisfying $\RCA+\ST$. Consequently $\RCA+\ST$
is $\Pi^1_1$-conservative over $\Base$.
\end{thm}
\begin{proof}
Let $\cM=(M,\cS)$ be countable and satisfy $\Base$. Fix a valid
instance in $\cM$. The limit image of the rationals may only be a
definable class. In the definition of a condition in
Lemma~\ref{S:lem:cone} replace $E$ by this image and use $M$-finite
sequences. Validity of a condition is $\Sigma^0_2$ with old parameters.
For example, one can exhibit the rational preimages of the floor
and an intermediate point, together with stabilization stages.
The order between valid conditions is just prefix extension and
nondecrease of the floor. Lengths beyond any prescribed $m\in M$
are dense. Choose enough rationals in a smaller gap and bound the
stabilization stages for their $M$-finite list by $\Sigma^0_2$
bounding. This yields an actual finite code in $M$.

\sect{Deciding universal formulas}
Use the graph of the generic sequence $G$ as the new predicate.
A finite computation of a bounded formula with this predicate is
settled on a sufficiently long stem. The required length for each
instance of a bounded formula can be bounded using its terms and
the number parameters, independently of $G$. For
$\psi(G)=\forall v\,\theta(G,v)$ with bounded matrix and any fixed old
parameters, say that $(\sigma,a)$ \emph{certifies} $\psi$ if no finite
descending extension of $\sigma$ ending above $a$ settles a failure of
$\theta$ at any $v$. Extensions checked here need not themselves be
conditions. This makes certification a $\Pi^0_1$ test once $\sigma,a$
are given. One may use finite computation records to express settlement.

The conditions either certifying $\psi$ or already settling an instance
of its negation are dense. Choose $b$ as in Lemma~\ref{S:lem:cone}.
A finite counterexample above $b$ works at floor $a$. If there is none,
the unchanged stem at floor $b$ certifies $\psi$. Both kinds of decision
persist. Meet these dense sets for every such formula with all parameters
in $M,\cS$. Along a chain meeting the length requirements a certificate
implies truth. Conversely, every true universal formula has a certificate
on the chain, by the decisions just imposed.

\sect{Preserving least numbers}
For each $\varphi(x,G)=\exists u\,\psi(x,u,G)$ with $\psi$ universal
as above and each current condition $p$, consider in $\cM$ the predicate
\[
 R_p(x)\quad\longleftrightarrow\quad
 \exists q\le p\ \exists u\
       \big(q\text{ is valid and certifies }\psi(x,u,G)\big),
\]
where $q\le p$ means stronger. This is $\Sigma^0_2$. If some $x$
works, use the $\Sigma^0_2$ least-number principle in $\cM$ to take
the least such $x$, then extend to a witnessing $q$. If none works,
stay at $p$. Schedule this step for each formula and parameter tuple.
For the resulting $G$, every true instance of $\varphi$ has a witness
and a certificate, hence belongs to $R_p$ by passing further down the
chain if necessary. A least candidate selected at that step is true.
Thus each nonempty $\Sigma^0_2$ predicate has a least element.

\sect{Closing under comprehension}
The expansion by $G$ satisfies $\ISI$. Take all sets
$\Delta^0_1$-definable using $G$ and finitely many old parameters.
This preserves $\ISI$ and gives $\RCA$. Indeed bounded tests with the
newly defined predicates have equivalent positive and negative
$\Sigma^0_1$ descriptions, by bounding finitely many computation
records using $\Sigma^0_1$ induction. Substitute the appropriate
description at the innermost unbounded quantifier. This keeps
$\Sigma^0_2$ formulas at their original complexity and also verifies
closure under repeated $\Delta^0_1$ definitions.

Iterate over the countable parameter tuples from all stages. The
union still satisfies $\Base$ by arithmetic absoluteness between
stages with the same numbers. The same absoluteness applies to validity
of each limit array, so all instances in the union have solutions.
Theorem~\ref{S:th:main}(iv) gives $\ST$. A counterexample to a
$\Pi^1_1$ sentence in a countable model persists under such an extension.
This proves conservation and finishes Theorem~\ref{S:th:main}.
\end{proof}

\begin{cor}[Independent choices]\label{S:cor:choices}
Suppose $\theta(X,n,a)$ and $\chi(X)$ are arithmetical, with any
additional universally quantified number parameters. If $\RCA+\ST$
proves
\[
      \forall X\ \big(\chi(X)\to
               \exists g:\N\to\N\ \forall n\,\theta(X,n,g(n))\big),
\]
then $\Base$ already proves it.
\end{cor}
\begin{proof}
Start with a countable countermodel of $\Base$ and a fixed $X$
satisfying $\chi$ without such a selector. In each one-step extension
in Theorem~\ref{S:th:preserve} add requirements for every old oracle
$Z$ and internal index for a putative selector computable in
$Z\oplus G$. Use the argument of Lemma~\ref{S:lem:cone} on $M$-finite
stems with $S_n$ defined by $\theta$. If for every $n$ there is some
answer on a finite extension above the chosen $b$, and no answer is
wrong, the first answer search gives a total function of the old
model by recursive comprehension. The search uses the old order as
an additional oracle and the numbers $\sigma,b$. It does not evaluate
$\theta$. Otherwise force either a wrong answer or divergence.
These requirements are countable and can be interleaved with the
induction steps. Truth of $\theta$ for fixed old arguments is
absolute through the construction. All functions added by recursive
comprehension are computed from the new predicate and a finite join
of old parameters. Thus no selector exists in the union.
\end{proof}

\begin{cor}[Proof-theoretic ordinal]\label{S:cor:ordinal}
For either $T=\RCA+\ST$ or $T=\RCA+\DL{\Q}$ we have
\[
             |T|_{\Pi^1_1}=\omega^{\omega^\omega}.
\]
\end{cor}
\begin{proof}
Use the supremum of the types of recursive orders whose well-foundedness
$T$ proves, as in \cite[Definition 2.1]{BW}. For comparison,
Buriola, Cozzi, Dammrau and Freund \cite[Definition 3.2]{BCDF}
use primitive recursive comprehension terms for the orders.
The conservation argument below applies to either choice of
presentations, since it treats each fixed order separately. Each well-foundedness
assertion is $\Pi^1_1$. Since $T$ extends $\Base$ and is conservative
for these assertions, the two suprema coincide. The value for
$\Base$ is the usual ordinal of $\Sigma^0_2$ induction, recorded in
\cite[Lemma 2.1 and Proposition 2.4]{BW}.
\end{proof}
The equality of these suprema does not identify the two theories.
For example, the computable $\omega$-model satisfies $\Base$ but
fails slow induction, as follows also from the computable order
in the proof of \cite[Proposition 1.4]{F}.

\section{Uniform content of the limit formulation}\label{S:sec:uniform}

We specify the instance data because the corresponding reverse
mathematical equivalence alone does not determine a uniform reduction.
For the terminology of the first-order and deterministic parts of
descending-sequence problems see Goh, Pauly and Valenti \cite{GPV}.
In this section all inputs and outputs use ordinary computable
codings on Baire space. A Weihrauch reduction $P\le_{\rm W} Q$
computably transforms a $P$-input into a $Q$-input, and then
computably transforms the original input and any solution of the
latter into a solution of the former.

\begin{defn}[Two descent problems]
Consider two search problems with the following promises.
\begin{enumerate}
\item $\mathsf S$ receives an order $X$ and a pointwise convergent
array whose limit is a descent in $X$. It must output a descent in
$2^X$.
\item $\mathsf Q$ receives an order $A$ and a pointwise convergent
array whose limit embeds $\Q$ into $A$. It must output a descent in
$A$.
\end{enumerate}
Write $C_{\N}$ for closed choice on the naturals, given an enumeration
of the complement of a nonempty set. Equivalently one can ask for
the final value of an eventually constant sequence of numbers.
Indeed the least number not yet excluded stabilizes, and conversely
the stages after which there is no further change form a nonempty
co-c.e.\ set relative to the input. Write $\lim$ for taking the
limits of countably many such sequences at once.
\end{defn}

\begin{prop}[The uniform degree]\label{S:prop:weihrauch}
The two problems are Weihrauch equivalent and
\[
            C_{\N}<_{\rm W}\mathsf S\equiv_{\rm W}\mathsf Q
                   <_{\rm W}\lim,\qquad
            \widehat{\mathsf S}\equiv_{\rm W}\lim .
\]
The hat denotes countably many parallel instances. Both the largest
natural-number-output problem reducible to $\mathsf S$ and the
largest single-valued Baire-space-output problem reducible to it
have degree $C_{\N}$.
\end{prop}
\begin{proof}
For $\mathsf S\le_{\rm W}\mathsf Q$, let $x_i$ be the limiting
descent. A copy of $H$ in $2^X$ is given by
$F\mapsto\{x_i:i\in F\}$. The first differing index gives the
largest differing exponent. Applying the given approximations to
each finite $F$ gives the required approximation after restriction
to a computable copy of $\Q$ in $H$. Use a default on malformed
finite guesses.

For $\mathsf Q\le_{\rm W}\mathsf S$ apply Proposition~\ref{S:prop:binary}.
The true nodes have a uniform approximation, using the
most recent change stage seen in each column. To remove the one parameter
$e(\varnothing)$ in the proof, observe that every word of an
infinite descent has a nonempty true prefix. Otherwise all later
words would be bounded in code by the finite initial segment
argument. Omit the empty candidate and take the maximum over
nonempty surviving prefixes only. There is always one, and its
true contribution still gives an upper estimate. The searches of
Lemma~\ref{S:lem:upper} are uniform.

For $C_{\N}\le_{\rm W}\mathsf Q$, let $c_s$ be eventually constant.
Partition the stages into successive maximal intervals of constant
value. Each interval is ordered as the corresponding initial segment
of a fixed enumeration of $\Q$, restarting at index zero at each
change. Put the intervals in chronological order. This comparison
is computable using just the input through the larger of two stages.
The last interval is a copy of $\Q$ with a limit approximation
obtained by guessing its start to be the most recent change.
Every earlier interval lies in a finite initial segment.
The first point $t$ of any descent therefore returns the final
value $c_t$.

Now suppose a reduction with postprocessor $\Psi$ uses one instance
of $\mathsf Q$. Use $C_{\N}$ to obtain the limiting image $b$ of
one fixed rational. Search for a finite descending word ending
above $b$ on which $\Psi$ returns its numerical answer. Such a word
exists because the copy contains an infinite descent above $b$.
Every word found this way extends to an infinite descent by using
the copy below $b$, so the answer is valid. For a single-valued
Baire-space output, perform this search separately for each digit
with the same $b$. The finite words need not be compatible because
the output is unique. This proves both maximality assertions,
since the eventual-value problem is itself single-valued.

The upper bound by $\lim$ follows by computing the embedding and
reading a descending sequence from it. The parallel statement
follows by coding the countably many limit tables into a single
one and using the lower bound by $C_{\N}$ in each coordinate.
The strict lower inequality holds because $\mathsf S$ has a
computable instance without computable solution
\cite[proof of Proposition 1.4]{F}, whereas every computable
instance of $C_{\N}$ has a computable solution.
For the strict upper inequality, $\lim$ can output the halting
set from a computable input, while the deterministic bound just
proved precludes this for $\mathsf Q$.
\end{proof}

Here $\mathsf Q$ comes with the approximating array. In particular
the proposition does not silently replace such an array by an
arbitrary descent in $D_{\Q}(A)$. In Lemma~\ref{S:lem:stable} the
convergence of the columns was obtained under the additional
assumption $\WO(A)$.

\subsection{An equivalent principle about finite lists}\label{S:sec:traces}

There is an alternative description with no linear orders in its
statement. It also explains the role of the bound $2^n$ in extracting
a descent from a binary power.

\begin{defn}[Traces of limits]
Let $\mathsf T$ take as input an array of natural numbers $f_s(n)$
which is eventually constant in $s$ for each $n$. An output is a
coded enumeration, on each input $n$, of at most $2^n$ numbers
including $\lim_s f_s(n)$. Equivalently a single output array
specifies at each step a value or a pause for each $n$. Count
repetitions towards the bound. There is no signal that a list is
complete. Write $\operatorname{Tot}(\mathsf T)$ for the assertion
that every instance has an output.
\end{defn}

\heading{Relation to traceability}
The output here is an enumerable trace. The uniform bound and the
absence of a completion signal place the problem close to c.e.\
traceability \cite{Ish} and to the trace notions used in
\cite{TZ,FNS}. The quantifiers play different roles. In a lowness
notion one fixes an oracle, specifies which functions are to be
traced and restricts the oracle available for enumerating the
traces. Here a convergent approximation is the instance and the
enumeration is a new set requested in the model. In particular we
do not assume that it is computable from the instance. A trace of
an oracle jump would also have to handle partial computations.
Every column in our instance has a limit.

\begin{ex}
The list for column zero must eventually give the unique correct
answer. In column one the list may first issue $9$ and then $4$,
with the limit equal to $4$. If the limit were $9$, the same list
would be legal. A pause after the first value cannot certify that
the column has settled. Repeated entries can be suppressed by
a bounded check of the earlier stages.
\end{ex}

\begin{lem}[Bounding]\label{S:lem:bound}
Over $\RCA$, $\Tr$ implies $\BS$.
\end{lem}
\begin{proof}
Suppose $\forall i<k\,\exists u\,\forall v\,R(i,u,v)$ with bounded
matrix. Let $f_s(i)$ be the least $u\le s$ passing the tests through
$s$, with a default of zero, and set $f_s(i)=0$ for $i\ge k$.
For each fixed $i<k$ a least genuine witness exists by the
$\Pi^0_1$ least-number principle. A common stage rejects the smaller
candidates by $\Sigma^0_1$ bounding. Thus every column stabilizes.

In an enumeration given by $\Tr$, the number of events at columns
below $k$ through a stage $t$ is bounded by $2^k-1$. There is a
stage attaining the greatest possible count by the bounded
$\Sigma^0_1$ maximum principle in $\RCA$. No later event can occur
in these columns. One more than the maximum of zero and the entries
so far bounds witnesses for all $i<k$. Pairing witnesses gives the
full scheme.
\end{proof}

Use $\Tot(\mathsf P)$ to denote existence of a coded solution for
each coded instance of a problem $\mathsf P$ with its stated
arithmetical promise. Thus $\Tr=\Tot(\mathsf T)$.

\begin{thm}[Trace characterization]\label{S:th:trace}
Over $\RCA$ we have
\[
           \ST\quad\longleftrightarrow\quad
                    \ISI\ \land\ \operatorname{Tot}(\mathsf T).
\]
For the search problems, $\mathsf S\equiv_{\rm W}\mathsf T$.
Consequently any fixed positive finite number of parallel calls
to $\mathsf S$ can be replaced by one.
\end{thm}
\begin{proof}
We prove both reductions over $\cB$ with uniform algorithms.
Over $\Base$, Freund's Lemma 4.1 identifies $\ST$ with totality
of $\mathsf S$. This will suffice for the displayed equivalence.

\sect{From descents to lists}
Given $f_s(n)$, use the tree of Section~\ref{S:sec:lim} with
$b_s(n)=f_s(n)$. As in Proposition~\ref{S:prop:binary}, the true nodes
give an approximated descent in its Kleene--Brouwer order $X$ on
nonempty nodes. Take a solution $(w_j)$ in $2^X$, each $w_j$ written
as a word of decreasing exponents in $X$.

Here is the finite version of the procedure of Marcone and
Montalb\'an \cite[Theorem 3.1]{MM}. Start at $(j,i)=(0,0)$ and read
$w_j(i)$. At a correct state every later word agrees with $w_j$
in positions below $i$. If some $k>j$ has a defined entry at $i$
strictly below $w_j(i)$, go to $(k,i)$ for the least such $k$.
Otherwise go to $(j,i+1)$. In the second case no later word ends
at length $i$, because the word after it would have to be smaller
with the same prefix of length $i$. Hence the entry at $i$ is fixed
on the tail. The current word has another entry, since otherwise
there would again be no smaller word with this longer common prefix.
Both moves read a strictly smaller exponent and maintain the invariant.

For use over $\cB$ we give the full finite-history argument.
Label the search for a smaller entry by $1$ and the move to the
next position by $0$. For fixed $n$, call a binary string of length
$n$ feasible if all its $1$ moves have witnessed least successes.
For a $0$ move impose no negative test. If a move gives an undefined
state, enter a dummy state in which only $0$ is allowed. Feasibility
is $\Sigma^0_1$ in the given words, since the finite record includes
all positive searches. The all-zero string is feasible, and every
feasible prefix admits padding by zeros. The lexicographically
greatest feasible string exists by $\Sigma^0_1$ induction. At each
real state it makes the correct choice. An omitted possible $1$
could replace a $0$ and be followed by zeros, contradicting maximality.

Along this fixed coded record the common-prefix assertion and
existence of the current entry follow by $\Pi^0_1$ induction using
the two cases above. In particular the dummy state is never reached.
The records are coherent as $n$ varies, since restriction preserves
maximality by zero padding and the positive search uses a least
witness. We have used no recursion with a jump oracle and have not
formed the infinite correct history.

Each correctly read exponent is a true node. Otherwise, extending
that history by more steps than the code bound on its initial
segment would contradict Lemma~\ref{S:lem:error} and finite pigeonhole.
After $n$ moves the true node $\sigma$ has length at least $n+1$.
Thus $f_{\sigma(n)}(n)$ is the final value sought.

For the actual enumeration run all $2^n$ strings of choices for
$n$ moves in parallel. In the first kind of step wait for the least
witness. In the other step move immediately, checking only that
the new position exists. Discard undefined positions. Each completed
history with a long enough final node issues the displayed value
once, and the correct one is among them.

\sect{From lists to descents}
Let $x_s(i)$ approximate a strictly descending sequence in $X$.
For $n\ge0$ put $\ell_n=4+2n$. Feed $\mathsf T$ the approximation
to the last change stage of the whole tuple
$(x_s(0),\ldots,x_s(\ell_n-1))$, including stage zero.
The tuple stabilizes by $\Sigma^0_2$ bounding. Given a solution,
at time $t$ let $m_t(n)$ be the largest stage so far listed for $n$,
or zero if none. The list eventually contains the actual last
change stage, so the tuple read at $m_t(n)$ is eventually correct.

Use the list for $0$ for the first four positions. Wait for its
unique answer, which makes these positions permanently correct.
For $n\ge1$ use the list at $n$ for the two positions
$\ell_{n-1},\ell_{n-1}+1$, reading $x_{m_t(n)}$ there. The pair
can change at most $2^n$ times. At length $k=4,5,\ldots$ select
a later time when the first $k$ guesses form a strictly decreasing
tuple in $X$. This is an effective search. For each fixed length
all the finitely many necessary correct answers have appeared by
some time, and from then on the respective tuples are correct.
Denote the selected tuple by $a_k$.

Set $r_4=1/2$. When passing from $a_k$ to $a_{k+1}$ let $i$ be the
first position of disagreement below $k$, or $k$ if the entire old
tuple is preserved. Set
\[
                       r_{k+1}=r_k-2^{-i}.
\]
These dyadics stay positive. Indeed, steps with no disagreement
have total cost bounded by $\sum_{k\ge4}2^{-k}=1/8$.
Charge a disagreement to the block containing its first position.
The total cost of these steps is bounded by
\[
          \sum_{n\ge1}2^n 2^{-\ell_{n-1}}
                 =\sum_{n\ge1}2^{-n-2}=1/4 .
\]
Inside the theory these are just upper bounds on finite geometric
sums, with all denominators cleared. Each charged change consumes
a new enumeration event in that block since the preceding selected
time.

Write $r_k$ in exactly $k$ binary places after the point, padding
with zeros. Output the subset of $X$ consisting of those $a_k(j)$
whose bit at position $j$ is one, with position zero of weight
$1/2$. Since $\lfloor 2^i r_{k+1}\rfloor=\lfloor 2^i r_k\rfloor-1$,
the first differing bit occurs strictly before $i$, changing from
one to zero. The exponents through that bit agree in both tuples,
and all later exponents are smaller in their respective tuples.
This proves strict descent in $2^X$.

The two constructions prove both equivalences, since $\ST$ already
implies $\ISI$. For the last assertion, combine the values of
finitely many arrays in one tuple at each $n$. Apply $\mathsf T$
once and project each listed tuple to its components.
\end{proof}

\begin{ex}[A first correction]
Assume the first transition keeps all four entries of $a_4$.
Then $r_4=.1000_2$ becomes $r_5=.01110_2$. If the first change
on the next transition is in position $4$, then $r_6=.011000_2$.
The changed exponent itself need not compare in the desired
direction. The bit of weight $2^{-4}$ has already dropped, and the
exponent at that position is still the old one.
\end{ex}

\begin{cor}[Other bounds]\label{S:cor:otherbounds}
The same uniform degree is obtained by replacing $2^n$ with any
computable nondecreasing unbounded positive bound $h$ with $h(0)=1$.
Over $\cB$ the corresponding existence principles are equivalent
even with a given code for such a bound.
\end{cor}
\begin{proof}
To get lists of capacity $g(i)$ using lists of capacity $h(n)$,
take $a_0=0$ and choose $a_{n+1}>a_n$ with
$g(a_{n+1})\ge h(n+1)$. At input $n$ request the tuple for
$a_n\le i<a_{n+1}$. Each projection receives at most
$h(n)\le g(i)$ entries. Interchange $g,h$ for the converse.
\end{proof}

For constant capacity $k\ge1$ the existence principle instead gives
$\ACA$ over $\Base$. On a convergent array request lists for the
whole prefixes through $n$. Let $d\le k$ be largest such that
arbitrarily far out some prefix list attains at least $d$ entries.
This maximum exists by the finite bound (or $\ISI$). Beyond a fixed
threshold no list has more than $d$ entries. On input $i$, find a
prefix ending at or past $i$ and this threshold with $d$ entries
already listed. One candidate is the correct tuple. Eliminate
candidates using the stage approximations only when they encode
a falsifiable assertion. More precisely, apply this argument to
the array of tuples of \emph{last change stages} for the first
$n+1$ columns, checking both that each claimed stage is a change
stage and that no later change is ever seen. All incorrect tuples
are eventually rejected, and the remaining identical tuples give
the true answer. Thus arbitrary limit arrays can be evaluated,
including a jump approximation. The converse follows by comprehension.

\subsection{Finite stabilization and the role of bounding}

Write $\mathsf P_{\rm fin}$, for $\mathsf P=\mathsf S,\mathsf Q,\mathsf T$,
when the input promise includes
\begin{equation}\label{S:eq:finitestab}
 \forall k\,\exists s\,\forall t\ge s\,\forall i<k\
                         f_t(i)=f_s(i).
\end{equation}
For an embedding use the fixed enumeration of its domain. This is
a promise and supplies no modulus. Write $\Trf=\Tot(\mathsf T_{\rm fin})$.
On the standard numbers these promises agree with the original ones.

\begin{prop}\label{S:prop:fin}
Over $\RCA$ the following equivalences hold.
\begin{align*}
 \Trf&\ \longleftrightarrow\ \Tot(\mathsf S_{\rm fin})
        \ \longleftrightarrow\ \Tot(\mathsf Q_{\rm fin}),\\
 \Tr&\ \longleftrightarrow\ (\BS\land\Trf)
     \ \longleftrightarrow\ (\BS\land\Tot(\mathsf S))
     \ \longleftrightarrow\ (\BS\land\Tot(\mathsf Q)).
\end{align*}
\end{prop}
\begin{proof}
In Lemma~\ref{S:lem:error} both uses of bounding are exactly instances
of \eqref{S:eq:finitestab}. Approximating the true nodes through a
given finite level now gives a simultaneously stabilizing tuple.
The dyadic embedding in Proposition~\ref{S:prop:weihrauch} uses
only a computably bounded part of the array for each finite list
of arguments. The same applies to the tables in
Proposition~\ref{S:prop:binary}. The finite-history argument for
$\mathsf S_{\rm fin}$ to $\mathsf T_{\rm fin}$ was given using only
$\Sigma^0_1$ induction once the code bounds were available.

In the opposite direction the approximated last-change stages for
the first $m$ tuples stabilize together by using \eqref{S:eq:finitestab}
on the longest tuple. For the effective search for $a_k$, fix one
common true stabilization stage for all the required columns of the
original input. This gives a finite code of the last-change stages
to be covered. Their appearances in the lists have a common bound by
$\Sigma^0_1$ bounding. The remaining estimates concern finite records
only. This proves the first line. Lemma~\ref{S:lem:bound} and the fact
that $\BS$ supplies \eqref{S:eq:finitestab} for every pointwise
convergent array give the second.
\end{proof}

There is an alternative way of removing $\BS$ as a separate
hypothesis, at the cost of a well-ordering assumption.

\begin{prop}\label{S:prop:ww}
Over $\RCA$,
\[
  \Trf\ \land\ \WO(\omega^\omega)\quad\longrightarrow\quad\BS .
\]
Thus over $\RCA+\WO(\omega^\omega)$ the totalities of the six
problems in Proposition~\ref{S:prop:fin} are all equivalent.
\end{prop}
\begin{proof}
Suppose $\BS$ fails. As in Lemma~\ref{S:lem:bound} we get a coded
array on $i<k$, $k>0$, with individually stabilizing columns but no
common stabilization stage. Use the predicate
\[
  U(t)\quad\longleftrightarrow\quad
  \exists i<k\ (t\text{ is the last change stage in column }i).
\]
It is $\Pi^0_1$ by $\Sigma^0_1$ bounding and is unbounded. Its
restriction to each bounded interval is coded by $\Sigma^0_1$
induction, by bounding the refutations or by maximizing the
number of refutations seen. Any such finite restriction has at
most $k$ elements. To see this with the witnesses coded, tabulate
the last-change tests for all bounded pairs $(t,i)$ by the same
argument. Distinct true stages require distinct columns.

Let $d(n)$ count the members of $U$ up to and including $n$, and
let $v(n)$ be the least member strictly greater than $n$. Then
\[
             x_n=(k-d(n),v(n)-n)\in (k+1)\times\N
\]
is strictly decreasing lexicographically. If $n+1$ belongs to
$U$, the first coordinate decreases. Otherwise the second
decreases with the first fixed. This is an instance with the
promise \eqref{S:eq:finitestab}. At stage $s$ use the last changes
seen by $s$ and search up to $s$ for the next one, with a default.
For all $n\le m$ we only need the true table through $v(m)$.
The tests through this bound settle together by $\Sigma^0_1$
bounding on the refutations, even though no uniform bound on the
last changes in the $k$ columns exists.

By Proposition~\ref{S:prop:fin} we obtain a coded descent in
$2^{\omega\cdot(k+1)}$. Map a finite subset to the polynomial
whose coefficient at degree $j\le k$ is the sum of $2^a$ over
its points $(j,a)$. Comparing at the greatest differing degree
embeds this order into $\omega^\omega$, a contradiction.
\end{proof}

\subsection{Low solutions and bounds on families of solutions}

\begin{prop}\label{S:prop:low}
Fix $Z$. Every $Z$-computable instance of $\mathsf S,\mathsf Q$ or
$\mathsf T$ has a solution $G$ low over $Z$, meaning
$(Z\oplus G)'\le_T Z'$. However, for each fixed $V\ge_T Z$ with
$V'\le_T Z'$ there is a $Z$-computable instance of each of the
three problems with no $V$-computable solution.
\end{prop}
\begin{proof}
For the first part use $\mathsf Q$. The given embedding can be
evaluated by $Z'$. Use the stems and floors of
Lemma~\ref{S:lem:cone}, carrying rational names for the floor and
a point in the gap. For the $e$-th jump bit choose $b$ as in
that lemma, leaving a further named point above it in the gap.
Ask $Z'$ whether any finite descending extension ending above $b$
gives convergence on input $e$ for program $e$ with the joined
oracle. This search uses only $Z$ and finite parameters.
If so, find such an extension and keep the old floor, with $b$ now
in the gap. Otherwise raise the floor to $b$. Lengthen the stem
using the embedding and retain a named point in the new gap.
The construction and the decisions are computable in $Z'$, so
the resulting sequence has the stated jump bound.

For the other assertion use $\mathsf T$. On $n$ run the $n$-th
$V$-oracle enumeration at $n$ and consider only its first $2^n$
outputs. The maximum of these values and zero is computable in
$V'$ by asking successively whether a next output exists.
Add one to obtain $f(n)$. This is a $Z'$-computable total function,
so it has a $Z$-computable limit approximation. Its lists cannot
be enumerated by $V$, by diagonalization at the index of the
proposed enumeration. The reductions transfer both assertions.
This recovers the obstruction in the proof of
\cite[Proposition 1.4]{F} without requiring a uniform choice
of any correct history.
\end{proof}

Iterating the first part produces an $\omega$-model of $\RCA+\ST$
containing $Z$ in which every member joined with $Z$ is low over
$Z$. By the second part no one real low over $Z$ computes all the
members of any such model. These two forms of a jump bound are
therefore genuinely different.

\section{Conservation for lists}\label{S:sec:low}

Here we work with a model \emph{topped} by $Z$, meaning that its
sets are the sets computable in $Z$ on its number domain $M$.
We use internal computations, and $Z'$ initially denotes a predicate
on $M$. A predicate is \emph{regular} if all its bounded initial
parts have finite codes in $M$. Regularity of $Z'$ follows from
$\Sigma^0_1$ induction with $Z$. We need an analogous assertion for
the jump after adjoining a solution. This is stronger than merely
having a pointwise definition of the new jump.

\begin{lem}[Finite decisions]\label{S:lem:lowfinite}
Let $(M,\cS)$ be a topped model of $\RCA$. For each instance of
$\mathsf Q_{\rm fin}$ in this model there is a solution $G\subseteq M$
such that $(Z\oplus G)'$ is regular and $\Delta^0_2$ in $Z$. The same
holds for finding a path in any infinite binary tree in the model.
In each case the extension topped by $Z\oplus G$ satisfies $\RCA$,
and preserves $\BS$ if it holds in the original model.
\end{lem}
\begin{proof}

\noindent
The main difficulty is that the model may lack a code for the
sequence of answers to jump questions. For a fixed length we shall
first list all the rational arguments that could be needed, even
along wrong guesses. This list is independent of the witnesses to
positive answers. Its limiting values are available by the strengthened
finite promise. The remaining choices can then be made by maximizing
a bounded existentially defined set.

\sect{The rational grid}
Use $G$ to code the graph of a sequence. Write $e$ for the
limiting embedding. Begin with the stem consisting of $e(2)$ and
the open interval of rational names $(a,b)=(0,1)$, with $e(b)$
below the last term. At step $m$ put $c=(a+b)/2$. The positive
test asks for a finite descending extension of the stem, possibly
the same stem, ending strictly above $e(c)$ on which the $m$-th
jump computation in $Z\oplus G$ converges. All graph queries to
$G$ must be settled by the finite sequence. When the test succeeds
take the least coded witness, including the computation, and
choose the interval $(a,c)$. Otherwise keep the stem and choose
$(c,b)$. If the chosen interval is $(u,v)$, append the term
$e(u+2(v-u)/3)$ and use $(u,u+(v-u)/3)$ as the next interval.
In both cases the invariant is preserved and length increases.
In the negative case every further term is above $e(c)$,
so the negative decision persists.

For example, the first midpoint is $1/2$. After success the
appended point has name $1/3$ and the new interval is $(0,1/6)$.
After failure the corresponding data are $5/6$ and $(1/2,2/3)$.
The next midpoint therefore has name either $1/12$ or $7/12$.
An arbitrarily long extension found by the positive test has no
effect on this pair of possibilities.

The names needed for the first $n$ steps, for \emph{all} choices of
positive and negative answers, form a primitive recursively generated
finite grid independent of any witnesses. By \eqref{S:eq:finitestab}
there is a code for the exact values of $e$ on this grid. With this
code fixed, a binary history of length $n$ is feasible if it records
least successes for its positive answers and takes the default negative
move at the other steps. A least success is found by testing bounded
witness codes in order with oracle $Z$. Feasibility is $\Sigma^0_1(Z)$.
Appending negative moves is always possible by bounded iteration
on the grid. Hence the lexicographically greatest feasible string
exists and gives the true answers, just as in Theorem~\ref{S:th:trace}.
The deterministic records agree under restriction. Their union is a
descending sequence defined on all of $M$.

Here is the maximality argument in detail. Code a success by $1$.
A feasible prefix with an available success has a feasible extension
by $1$ followed by default moves to the required length. Thus the
greatest feasible word cannot put $0$ there. A recorded $1$ already
has a witness. In particular, if the greatest word of length $n+1$
restricted to $n$ were smaller than the greatest feasible word of
length $n$, appending a default to the latter would contradict
maximality. When the grids for the two lengths are coded separately,
their entries at every common name coincide by uniqueness of the
limit. These arguments use bounded operations on records and the
$\Sigma^0_1(Z)$ maximum principle with a number parameter for the
grid. They do not iterate a recursion relative to $Z'$ in $M$.

Every bounded initial part of the jump is coded by one of these
strings. Indeed, any halting computation in the union is witnessed
on a stem covering its use, and a negative decision excluded even
that stem. The computation predicate is interpreted by finite
records. The graph of the union is regular since a stem of length
$n+1$ settles every query whose first coordinate is at most $n$.
This also explains why no closure of the model under a new
comprehension scheme was assumed.

Both values of a jump bit have $\Sigma^0_2(Z)$ definitions. Exhibit
the grid table and a stage after which it is unchanged, and the
finite record with its positive witnesses. Correctness of the
table from the stage on and absence of a greater feasible string
are $\Pi^0_1(Z)$ tests. These definitions are complementary by
existence, coherence and the decision property.

\sect{Binary trees}
Here the grid is unnecessary. Keep a tree given by an original
binary tree, a current prefix and a finite list of prohibited
convergences. At level $s$ prohibit witnessed computations by time
$s$ whose path queries are settled by that string, and require
compatibility with the prefix. At each even step consider adding
the next jump computation to the prohibited list. A positive test
exhibits an empty level of the proposed tree. In that case leave
the tree unchanged and record convergence. Otherwise add the
prohibition and record divergence. At the next step the positive
test exhibits an empty level after moving to the left successor
of the prefix. Move right on success and left by default.

All tests are existential relative to $Z$ and the finite
descriptions. Even erroneous negative moves allow arbitrary
further default moves as descriptions. The same maximal-string
argument supplies the true histories at every length. Along a
fixed such history the retained tree is infinite by $\Pi^0_1$
induction. In the prefix step two finite successors would supply
an empty level by taking the larger bound above the prefix.
The prefixes therefore give a path, and the even steps decide
its jump. This proves regularity and the two definitions as before.

\sect{Induction and bounding}
Put $B=Z\oplus G$. For a regular oracle $B$ every $\Sigma^0_1(B)$
test reduces to membership in $B'$ by an elementary index
transformation. One may code the required finite oracle segments
to simulate bounded matrices. On each bounded domain the indices
are bounded. Thus regularity of $B'$ gives finite codes for the
truth tables and hence the $\Sigma^0_1$ least-number principle
with $B$. The sets computable in $B$ form a model of $\RCA$.

If the starting model satisfies $\BS$, each $\Sigma^0_2(B)$
predicate has a $\Sigma^0_2(Z)$ definition. For a prenex formula
write its inner universal test as nonmembership in $B'$ and use
the $\Sigma^0_2(Z)$ definition of that answer. Bounded collections
of such tests can be treated by coding the witnesses together
using $\BS$ with $Z$. Apply bounding in the old model to get
bounding with $B$. Substitution of computable predicates preserves
these schemes, as in Theorem~\ref{S:th:preserve}.
\end{proof}

\begin{thm}\label{S:th:lowcon}
The following are $\Pi^1_1$ conservation results.
\begin{enumerate}
\item $\WKL+\Trf$ is conservative over $\RCA$.
\item $\WKL+\COH+\Tr$ is conservative over $\cB$.
\end{enumerate}
\end{thm}
\begin{proof}
Start with a countable countermodel to a proposed universal set
sentence in the base theory. Retain the sets computable from
the join of the witnessing parameters. This gives a topped
countermodel with the same numbers. For (i) iterate
Lemma~\ref{S:lem:lowfinite}, successively scheduling all instances
and trees from all earlier stages. In the union the instances
still have the same arithmetic promises, and
Proposition~\ref{S:prop:fin} applies.

For (ii) interleave the same extensions with the path extensions
in Belanger's proof of conservation for cohesiveness
\cite[Lemmas 3.2 and 2.6, Section 5]{Bel}. We spell out the
interface. For a tree $\Delta^0_2$ in the current top $Z$, infinite
and binary, first adjoin a path at the level of $Z'$ while
preserving $\Sigma^0_1$ bounding there. Jump inversion then gives
an extension of the original topped model with a new top, the
same numbers and $\BS$, in which the chosen path is $\Delta^0_2$.
The input to each such step is precisely a countable topped
model with bounding. These steps and Lemma~\ref{S:lem:lowfinite}
can thus alternate. In the union every $\Delta^0_2$ infinite
binary tree has a $\Delta^0_2$ path, since each definition uses
only finitely many parameters. Belanger's Theorem~3 gives
$\COH$. The same union has $\BS$, weak K\"onig's lemma and
$\Trf$, hence $\Tr$. Both unions retain the original arithmetic
counterexample.
\end{proof}

\begin{cor}\label{S:cor:loword}
The theories $\RCA+\Trf$, $\RCA+\Tr$ and $\WKL+\COH+\Tr$
have proof-theoretic ordinal $\omega^\omega$. Theorem~\ref{S:th:introT}
holds.
\end{cor}
\begin{proof}
Use Theorem~\ref{S:th:lowcon} and \cite[Corollary 4.1]{BW} for
$\cB$. The lower bound for $\RCA$ already follows by taking
all standard finite lexicographic powers of $\omega$. The
computable $\omega$-model fails $\Trf$ by
Proposition~\ref{S:prop:low} with $V=Z=\varnothing$, so $\Tr$
strictly strengthens $\cB$. Corollary~\ref{S:cor:ordinal} separates
$\Tr$ from $\ST$ by the ordinal. The rational equivalence and
Corollary~\ref{S:cor:omegasep} give the last strict inequality.
\end{proof}

\section{An invariant for adding solutions}\label{B:sec:rank}

We now turn to the opposite separation. We want an array in the
original model whose limits cannot be covered by any trace in the
final model. A bound on the number of guesses works at the last
step, but during the construction a successful finite search may
produce an arbitrarily large finite set of alternatives. We allow
each guess to decrease an ordinal term. This makes it possible to
run all of those alternatives in one computation.

Fix $(M,Y)$ as in the expansion theorem. Work inside the ambient
structure $(M,\cA)$ where $\cA=\Def(M,Y)$. It satisfies $\ACA$ by
substitution of definitions. A set or function called computable in
$Z\in\cA$ is computed in $M$ by a total oracle program, with an index
in $M$. A finite object is coded in $M$. All quantification over
programs, times and lengths in an internal construction is in $M$,
including nonstandard values. A closed class relative to $Z$ is given
by a $Z$-computable binary tree, or equivalently by enumerating the
forbidden cylinders relative to $Z$. Nonemptiness refers to the ambient
structure. By weak K\"onig's lemma there, it is equivalent to the tree
having nodes at each length. These conventions also apply when
$M=\N$.

\subsection{Heights and ordinal notation}

Use the usual finite Cantor terms below $\limOrd$. Write
$\OO_0=1$, $\OO_{h+1}=\omega^{\OO_h}$. For nonstandard $M$ we
will choose a nonstandard $h\in M$. In the standard case write
$h=\infty$, with $\OO_\infty=\limOrd$ denoting the entire system of
finite terms and $\infty-k=\infty$ for standard finite $k$.
The symbol $\infty$ is not a term. The operations used below are
syntactic. In particular $\alpha\ns\beta$ is the natural sum obtained
by merging exponent lists with multiplicities. At the heights used
here the terms below $\OO_h$ are closed under finite natural sums,
and
\begin{equation}\label{B:eq:height}
       \eta<\OO_{h-1}\quad\Longrightarrow\quad
                    \omega^\eta+1<\OO_h .
\end{equation}
Here and below the same display at height $\infty$ is read with
both bounds equal to $\limOrd$. The needed order laws follow by
finite list comparisons, uniformly in the height. In particular
one copy of $\omega^\eta$ strictly outweighs a finite natural sum
of monomials with exponents below $\eta$.

\begin{defn}[Ranked enumerations]\label{B:def:rank}
Fix an oracle $Z$, program $e$, and an initial rank $\alpha$.
On each input $n$ run the program with current rank $\alpha$.
Every new output is a pair $(v,\beta)$ consisting of a number and
a term strictly below the current rank. Accept the value $v$ and
change the current rank to $\beta$. A malformed or nondecreasing
output permanently stops acceptance. Allow infinite waiting between
outputs. Write $V^{Z}_{e,\alpha}(n)$ for the values thus accepted,
interpreting membership by a finite computation. For a fixed positive
function $f$ in the ambient structure write
\[
    \E_h(Z)\quad\longleftrightarrow\quad
       \forall e\ \forall\alpha<\OO_h\ \exists n\
          \forall v\in V^{Z}_{e,\alpha}(n)\ (v<f(n)).
\]
A program with no output on the witnessing input satisfies the
requirement there. The function $f$ is not an oracle of the programs.
\end{defn}

The bound $\alpha$ is fixed across all inputs to one program.
A simulation shows that $\E_h$ is downward closed under computability
and remains true upon decreasing the height. If $\E_h(Z)$ holds,
no $Z$-computable sequence descends indefinitely from an initial rank
below $\OO_h$. Otherwise run the same descent on every input, paying
one drop to output each successive natural number. Its accepted
values are unbounded on every input. In particular, in any one
computation under this invariant there are only internally finitely
many acceptances. If their number were unbounded, search for the
successive ranks to get a total descending sequence.

\begin{lem}[One array defeating all bounded lists]\label{X:escape}
Suppose $\E_h(Z)$ with $\omega<\OO_h$. For every $Z$-computable
enumeration of finite lists $F_n$ having a total $Z$-computable
bound on the number of outputs, some $n$ satisfies
$\forall v\in F_n\ (v<f(n))$.
\end{lem}
\begin{proof}
Compute the bound $g(n)$ before enumerating. Start at rank $\omega$
and use ranks $g(n)-1,\ldots,0$ on successive outputs, with no outputs
when $g(n)=0$. This is a single program with initial rank independent
of $n$. Apply Definition~\ref{B:def:rank}.
\end{proof}

\begin{lem}[Initialization]\label{B:lem:init}
There is a height $b$, equal to $\infty$ for the standard numbers
and nonstandard otherwise, and a positive $f$ with a $Y$-computable
convergent approximation such that $\E_b(Y)$.
\end{lem}
\begin{proof}
Let $W(h,Y)$ say that no $Y$-computable sequence descends indefinitely
in the terms below $\OO_h$. This is a fixed first-order formula
with $Y$. For each standard $h$ it holds in $(M,Y)$.

For detail, the usual finite-height induction argument works with
the predicate $Y$. Given induction for all arithmetical formulas
below $\alpha$, prove induction for a progressive formula below
$\omega^\alpha$ by applying induction on $\xi<\alpha$ to the
following assertion. Truth below any $\beta<\omega^\alpha$ extends
to truth below $\beta+\omega^\xi$. At $\xi=0$ use progressiveness.
For larger $\xi$, iterate the assertions at $\eta<\xi$ by ordinary
induction on a finite multiplier. The intervals up to
$\beta+\omega^\eta k$ cover the required interval as $\eta<\xi$
and $k$ vary, by Cantor normal form. Starting at zero gives induction
below $\omega^\alpha$. Iterating this argument a fixed standard number
of times starting at $1$ yields $W(h,Y)$. An infinite computable
descent would give a definable nonempty range with no least element.

For nonstandard $M$ use overspill on $W(h,Y)$ to obtain a nonstandard
$b$ satisfying it. In the standard case the actual well-ordering of
the finite terms suffices. Decode $n$ as a pair $(e,\alpha)$, using
a dummy enumeration for invalid codes or ranks outside the bound.
Set
\[
          f_s(n)=1+\max\big(\{0\}\cup
              \{\text{values accepted by time }s
                   \text{ by }(e,\alpha)^Y\text{ on }n\}\big).
\]
This is $Y$-computable with the number parameter $b$ when applicable.
Each column stabilizes by $W(b,Y)$, or by actual well-foundedness
in the standard case. Its limit $f$ belongs to $\cA$. The input
coding each program and rank witnesses $\E_b(Y)$.
\end{proof}

\subsection{Finite searches with several possible continuations}

\begin{lem}[Search trees]\label{B:lem:frontier}
Assume $\E_h(Z)$. Uniformly for each input $n$, start a search at
a root of fixed rank $\eta<\OO_{h-1}$. Each node has a $Z$-computable
search which either waits forever or succeeds once and then issues a
finite list of numerical values and a finite list of children, each
of strictly smaller rank. The lists may be empty. All data and
successor searches are uniform in the finite history. Then every
such search tree is internally finite, and for some input $n$ all
values issued anywhere in the tree are $<f(n)$.
\end{lem}
\begin{proof}
Dovetail the searches for all pending nodes. At a success, replace
that node by its children and output the maximum of the issued
values and zero. Use as new rank the natural sum
\[
           \mathop{\#}_{u\ {\rm pending}}\omega^{\eta_u},
\]
where $\eta_u$ is the rank of the pending node $u$. This decreases
strictly at each success, even for an empty list of values. Start
the enumeration at $\omega^\eta+1$, which is allowed by
\eqref{B:eq:height}. More explicitly, process at most one success
per step and use a fair schedule, for example by checking all
pending nodes of index at most the stage and processing the first
ready one. Unboundedly many successes would give a $Z$-computable
descent on that input. Thus there are finitely many successes,
and after the last, every pending search waits forever. All children
of successes have been listed. The resulting finite record is
available arithmetically in the ambient structure. Finally apply
$\E_h(Z)$ to the single enumeration so obtained. The maximum at
each success bounds every value it issued.
\end{proof}

Two features of this lemma will matter. The number of children need
not be bounded in advance. Also, a node that never succeeds has no
cost. We never use an oracle for nontermination in the ranked
enumeration. Only the subsequent selection of a solution uses the
arithmetically definable finite record.

\begin{ex}
Replacing one pending node of rank $2$ by $m$ nodes of rank $1$
could increase the sum of the ranks from $2$ to $m$. In the
enumeration above the contribution changes from $\omega^2$ to
$\omega\cdot m$, a strict decrease for every internal finite $m$.
The other pending terms do not affect that strict comparison.
\end{ex}

\section{Preserving the invariant}\label{B:sec:pres}

All constructions in this section are made in $(M,\cA)$. They will
be used only a standard finite number of times before any particular
external stage. In the nonstandard case the available height at each
such stage is still nonstandard. Every finite-extension statement
about an oracle computation includes its use, so that later extensions
preserve the recorded outputs. A computation on a finite binary stem
is certified only when it has asked no question outside the stem.

\begin{lem}[Closed classes]\label{B:lem:wkl}
Assume $\E_h(Z)$. For every nonempty $\Pi^0_1(Z)$ class in Cantor
space there is a path $P$ in the class, with $P\in\cA$ and
$\E_{h-1}(Z\join P)$.
\end{lem}
\begin{proof}
Given a current nonempty class with $Z$-computable tree $T$, fix one
program $e$ and rank $\alpha<\OO_{h-1}$ for $Z\join P$. For each
$n$ construct the tree of Lemma~\ref{B:lem:frontier}. A node carries
a cylinder $[\sigma]$ and a certified initial list of accepted
outputs on $n$, common to the cylinder. At the root the list and
string are empty, and the rank is $\alpha$. At later nodes the
rank is the last certified rank. If a finite simulation already
shows more than the recorded list, leave those further outputs
to be recorded one at a time.

For a node with $k$ outputs recorded, search for a level
$s>|\sigma|$ such that every $\tau\in T$ of length $s$ extending
$\sigma$ certifies at least $k+1$ acceptances by time $s$. This is
a $Z$-computable search. On success make one child for each such
$\tau$, issue its $(k+1)$-st value and attach its new rank. A dead
cylinder may have no children. Apply Lemma~\ref{B:lem:frontier} and
take the input it supplies.

There is a pending node with a path of $[T]$ in its cylinder.
Indeed follow any path of $[T]$ through the finite record, since
each success covers the old intersection. At this pending node
the search failed. The extensions in $T$ of $\sigma$ on which
the next acceptance has not yet been certified have unbounded
length, with the time bound at a string taken to be its length.
Weak K\"onig's lemma in the ambient structure gives a path with
no next acceptance. Restrict to the nonempty $\Pi^0_1(Z)$ subclass
of this cylinder with no such acceptance. Its earlier values were
all issued in the record and hence all are below $f(n)$.

For precision about iteration in $M$, enumerate the internal pairs
$(e,\alpha)$, skipping invalid pairs. At each step a suitable input,
pending node and nonempty restricted class can be selected by
arithmetical search on codes. Nonemptiness is an unbounded-level
test on a binary tree. Extend the chosen prefix to length at least
the step number while retaining nonemptiness. The resulting tree
index and prefix are the data for the next step. These tests are
fixed arithmetic formulas in $Z,f$ and the indices. Ordinary induction
in $(M,\cA)$ on codes of finite histories gives a history at every
length, choosing the least witnesses throughout. Their compatible
prefixes define $P\in\cA$. Each restriction persists, so all
requirements, including nonstandard ones, hold.
\end{proof}

\begin{lem}[Reservoirs]\label{B:lem:scott}
Under $\E_h(Z)$ there is $P\in\cA$ with $\E_{h-1}(Z\join P)$
and an arithmetically presented family $\cR$ containing $Z$, closed
under finite joins and relative computability, such that every
infinite binary tree in $\cR$ has a path in $\cR$. All members of
$\cR$ are computable in $Z\join P$.
\end{lem}
\begin{proof}
Use a binary code $P$ with columns $P_j$. Put
$Q_j=Z\join\bigoplus_{i<j}P_i$. Require
\[
 P_j(e)\ne \Phi_e^{Q_j}(e)
       \quad\text{whenever the latter converges to a bit}.
\]
This is a $\Pi^0_1(Z)$ class. It is nonempty in the ambient structure.
For each finite test bound, assign the finitely many queried column
segments in order of column index, choosing opposite bits for the
bounded diagonal computations that converge. In checking a prefix,
only computations contained in the prefix impose constraints.
Equivalently, temporarily extend earlier columns by zeros beyond
that prefix and satisfy every bounded test whose use is contained
in it. Induction on the finite column bound gives compatible answers
for that length. Apply weak K\"onig's lemma and then
Lemma~\ref{B:lem:wkl} to get an appropriate $P$.

Take $\cR$ to consist of sets computable in some $Q_j$, with $j$
ranging over $M$. A member is represented by $j$ and an index for
a total characteristic function. This is an arithmetical condition
in $Z,P$. If a tree is $Q_j$-computable, at a node having arbitrarily
long extensions use the index of the program that searches for a
child with bounded subtree and outputs its bit. The program ignores
its input. The corresponding diagonal bit of $P_j$ picks a child
with unbounded subtree. This gives a path computable in $Q_{j+1}$.
The family is closed as claimed. In particular any nonempty
effectively closed binary class relative to finitely many members
has a member in $\cR$.
\end{proof}

\begin{lem}[Cohesiveness]\label{B:lem:coh}
Let $(R_i)_{i\in M}$ be a uniformly $Z$-computable family. Under
$\E_h(Z)$ there is an unbounded set $G\in\cA$ with $\E_h(Z\join G)$
such that for each $i$ a tail of $G$ is contained in $R_i$ or in its
complement.
\end{lem}
\begin{proof}
Use a finite binary stem and an unbounded $Z$-computable reservoir
above its length. New ones may only come from the reservoir. At
step $i$ restrict the reservoir to an unbounded side of $R_i$
and add a fresh one. Interleave this with the following procedure
for all pairs $(e,\alpha)$ with $\alpha<\OO_h$.

Given the present condition, on each input $n$ search for a permitted
longer stem certifying the next accepted output of $e$ on
$Z\join G$, starting with none. On success issue its value with the
same new rank, replace the working stem by the chosen extension and
repeat, always recording one new acceptance at a time. Leave the
reservoir fixed except for removing initial segments. This is a
single $Z$-computable ranked enumeration with the original initial
rank. Take $n$ given by $\E_h(Z)$. The search has only finitely many
successes, and at its final stem no permitted extension can give a
further acceptance. Use that stem for the actual construction and
retain the tail of the reservoir. All later solutions satisfy this
requirement.

All choices, including the final stem of a search, are arithmetic
in $Z,f$ and the indices. As in Lemma~\ref{B:lem:wkl}, taking least
choices and using induction on finite histories gives an arithmetical
construction in $M$. Adding fresh ones at every step makes the
result unbounded.
\end{proof}

\subsection{The two sides of a partition}

\begin{lem}[Pigeonhole principle]\label{B:lem:ph}

Assume $\E_h(Z)$ and let $A_0,A_1$ be any partition of $M$ in
$\cA$. For some $i<2$ there is an unbounded $G\subseteq A_i$ in
$\cA$ satisfying $\E_{h-2}(Z\join G)$.
\end{lem}
\begin{proof}
Use $P,\cR$ from Lemma~\ref{B:lem:scott}. If $\cR$ has an unbounded
subset of either $A_i$, take it and use downward closure. Otherwise
every unbounded member of $\cR$ meets each $A_i$ unboundedly, since
a tail is again in $\cR$.

A condition has two finite binary stems $\sigma_i$ whose ones lie
in $A_i$, and a shared unbounded reservoir $X\in\cR$ above both
lengths. New ones must come from $X$, and the reservoir may be
thinned within $\cR$. Arbitrary prescribed growth on both sides
is possible. For the two proposed sets $G_i$ and for a pair of
requirements $(e_i,\alpha_i)$, $\alpha_i<\OO_{h-2}$, we will ensure
that for at least one $i$ there is an input $n$ on which
\begin{equation}\label{B:eq:disj}
             \forall v\in V^{Z\join G_i}_{e_i,\alpha_i}(n)
                                         \quad v<f(n).
\end{equation}
The same pair of sides is retained through the construction.

There are two partitions in the argument. The given $A_0,A_1$
determine which stems are legal. A later partition of the reservoir
will determine which computation is stopped. We may not ask the
first partition for advice in the enumeration to which
Lemma~\ref{B:lem:frontier} is applied. Instead, we retain a successor
for every finite assignment and select the legal one only afterwards.

\sect{A search independent of the actual partition}
For each $n$ build a search tree computable in $Z\join P$, using
the current stems and an index for $X$. At each node keep trial
stems $\tau_i$ extending the originals, lists of $k_i$ certified
acceptances on them, current ranks $\beta_i$ and a tail $V$ of $X$
above both lengths. Initially $k_i=0$ and $\beta_i=\alpha_i$.
The node rank is $\beta_0\ns\beta_1$. Trial stems are allowed to
disregard membership in $A_i$.

Search for a finite initial segment $F$ of $V$ such that for every
assignment of its elements to two colours there are a side $i$
and an extension of $\tau_i$, adding ones only on points of $F$
assigned colour $i$, certifying its next acceptance. The finite
witness includes a time and use bound for each assignment. A stem
may be extended with zeros past $F$. This is an effective existential
search relative to $Z,V$ since the witnesses form a single finite
list. Equivalently, one can search for one common bound on the
simulations and use $F=V\cap[0,s)$ at sufficiently large $s$.

On success create one child for each assignment, fixing one
witness for it. Update the indicated stem, issue the next value,
lower its rank to the corresponding accepted rank and keep the
other side unchanged. Restrict the reservoir to the tail past
the two uses and $F$. The natural sum drops strictly. Thus
Lemma~\ref{B:lem:frontier}, with oracle $Z\join P$ and height
$h-1$, applies. In particular for some input $n$ the record is
finite and every issued value is below $f(n)$. This uses the
whole finite set of alternatives. The computation of the record
by dovetailing has never queried $A_0,A_1$ or $f$.

For instance, on a two-element test set $\{u,v\}$ a successful
record has witnesses for the four assignments $00,01,10,11$. The
witnesses may extend different sides. For the assignment $01$ an
extension on side $0$ may add $u$ but cannot add $v$. Recording
all four witnesses keeps the construction of the record independent
of the given colour of either point.

\sect{Choosing inside the record}
Follow the assignments of the actual partition until a pending
node is reached. The trial stems here obey the original colour
restrictions, and all their recorded values on this input are
small. Since the pending search does not succeed, there is a
partition $V=V_0\cup V_1$ such that neither side $i$ permits
the next acceptance on an extension adding ones only in $V_i$.
Indeed, exclude precisely those binary assignments permitting a
finite witness for either side. If the remaining closed class
were empty, compactness would give the required successful finite
test. Internally the tree of assignments passing all bounded tests
has a node at each length, for otherwise that length and its tests
give a finite witness. This is a $\Pi^0_1(Z\join V)$ class, so the
partition can be taken in $\cR$.

Choose an unbounded part $V_i$ and use it as the new common
reservoir. The choice of $i$ here determines which computation is
blocked. Both actual colours still meet this reservoir unboundedly
by the initial case distinction. The stems and this reservoir force
\eqref{B:eq:disj} on side $i$, since any further acceptance there
would already be witnessed by a finite extension.

To make explicit the change of reservoir, let $q$ code the
index for $V$ over some $Q_j$ from Lemma~\ref{B:lem:scott}. For the
finite pair of stems reached in the record, the tree of admissible
assignments is computable in $Q_j$ using $q$ and the two finite
records as numbers. Require each length-$s$ string to pass the first
$s$ stages of the search for a forbidden extension, testing only
queries it settles. A path is available over $Q_{j+1}$, so both new
pieces of $V$ have indices in the family. We retain one unbounded
piece for \emph{both} stems. Its index is all that the next search
needs. Intersecting it with an actual colour class could lose that
index, and no such intersection is used.

\sect{One side for all requirements}
Interleave all pairs of requirements with extensions putting
arbitrarily large ones on both sides. The choices use only
arithmetical tests on finite records, indices for members of
$\cR$, and the fixed parameters $Z,P,f,A_0,A_1$. In particular
the choice of a partition above is a search over indices for
total sets in $\cR$ satisfying an arithmetic test. The internal
construction therefore yields $G_0,G_1\in\cA$ by induction on
codes of finite histories. If both failed the required invariant,
a failing pair, one program and initial rank on each side, would
contradict its own scheduled step. Hence one of these two unbounded
sets works for every program and rank.
\end{proof}

\begin{cor}[Pairs]\label{B:cor:pairs}
For a $Z$-computable two-colouring $c$ of pairs, $\E_h(Z)$ yields an
unbounded homogeneous $H\in\cA$ with $\E_{h-2}(Z\join H)$.
\end{cor}
\begin{proof}
Apply Lemma~\ref{B:lem:coh} to the rows $\{y>x:c(x,y)=1\}$. Let $G$
be the resulting set, in increasing enumeration $(g_j)$. Partition
indices $j$ by the eventual colour of $c(g_j,g_k)$ as $k$ increases.
This partition is in $\cA$. Use Lemma~\ref{B:lem:ph} over $Z\join G$
to choose an unbounded set of indices $K$ with common limit colour
$i$. Greedily choose the next index in $K$ colouring all pairs
with the finitely many previous choices by $i$. There is always
such a point by the common limiting colour and finite bounding
in the ambient structure. The resulting set of $g_j$ is computable
in $Z\join G\join K$ with the one number $i$ fixed, so downward
closure proves the claim.
\end{proof}

\section{The expansion and its counterexample}\label{B:sec:failure}

\begin{proof}[Proof of Theorem~\ref{B:th:exp}]
Starting at $Z_0=Y$ with height $b$, form an external increasing
chain of degrees $Z_s\in\cA$ for standard $s$, retaining
$\E_{b-2s}(Z_s)$. At a step solve a binary tree or a two-colouring
computable in some earlier $Z_t$ and join the solution to $Z_s$.
Use Lemma~\ref{B:lem:wkl} or Corollary~\ref{B:cor:pairs}, decreasing
the height by two in either case. Since $M$ is countable we can
schedule every internal index at every earlier stage, including
nonstandard indices. Invalid instances may be skipped. All heights
used are still above the standard finite ones.

Let $\cS$ be the union of the principal ideals of sets computable
in these $Z_s$. Its finite joins and recursive comprehension are
available by simulation. For comprehension, equivalent existential
and universal numerical definitions allow a search for a witness
on either side, with the old oracle parameters joined. Full
arithmetic induction holds by substitution in $(M,Y)$, since each
parameter is in $\cA$. The scheduling gives $\W$.

Use the array $f_s(n)$ of Lemma~\ref{B:lem:init}, which is already
computable in $Y$. Stabilization of each column is arithmetic in
$Y$ and $M$. If a trace existed in the union, one $Z_s$ would
compute its enumeration. Lemma~\ref{X:escape} would then give an
input on which all its values were smaller than the required limit.
Hence $\Tr$ fails. Theorem~\ref{S:th:introT} gives $\neg(\ST)$.
\end{proof}

\begin{cor}\label{B:cor:pi}
$\Wp$ is $\Pi^1_1$-conservative over $\R$.
\end{cor}
\begin{proof}
A counterexample in a countable model of $\R$ to a universal
second-order sentence with arithmetic matrix has a finite tuple
of witnessing sets. Join them into $Y$ and apply
Theorem~\ref{B:th:exp}. The witnesses and the numbers are unchanged.
\end{proof}

\begin{cor}[A common counterexample]\label{X:single}
For each $(M,Y)$ as in Theorem~\ref{B:th:exp} one may fix a single
$Y$-computable nondecreasing approximation in the stage variable
before adjoining any solutions. In the resulting expansion, for every
enumeration with a bound on the number of outputs given by any
function of the expansion, there is an input on which every output
is strictly smaller than the limit.
\end{cor}
\begin{proof}
Take the same approximation. The bound and the enumeration are
computable in a common $Z_s$, even if they first appear at different
steps. Use Lemma~\ref{X:escape} with this oracle.
\end{proof}

\subsection{An explicit order witnessing the failure}
One can also exhibit an order witnessing the failure without the
list-to-descent direction of Theorem~\ref{S:th:trace}.

Use the approximation $f_s(n)$ from Lemma~\ref{B:lem:init} and replace
it by
\[
                        d_s(n)=\min\{s,f_s(n)\}.
\]
It still converges to $f(n)$. Write $K_n$ for the last change stage
in column $n$, counting $0$ as a possible stage. Then $K_n\ge f(n)$.

Use the tree of Section~\ref{S:sec:lim} for the array $d_s$,
as in \cite[Proposition 1.4]{F}.

Let $X$ be the Kleene--Brouwer order on nonempty nodes, with longer
extensions smaller and first disagreements in increasing numerical
order. It is $Y$-computable. Use codes for finite strings at least
as large as each entry.

\begin{lem}\label{B:lem:lower}
There is a $\Delta^0_2(Y)$ descent in $X$. In the ambient structure
every descending sequence $(x_n)$ in $X$ satisfies
$x_n\ge_{\N} f(n)$ for every $n$, comparing numerical codes.
\end{lem}
\begin{proof}
The nodes $(K_0,\ldots,K_i)$ give the definable descent by their
last-change descriptions. Every node not on this path is below
every path node. If the first mistake is at $i$, it is a smaller
entry and the string has length at most $K_i$. All earlier nodes
in the order make a mistake by $i$, so their lengths and then
their entries have a common bound by finite bounding. Such a node
cannot occur in an infinite descent. On the true path lengths must
strictly increase, so the $n$-th node contains $K_n\ge f(n)$.
\end{proof}

The next lemma records a quantitative feature of the descent
extraction in Marcone and Montalb\'an \cite[Theorem 3.1]{MM}.
The issue is to enumerate a short list of candidates without asking
a jump which candidate is correct.

\begin{lem}[Finite lists of candidates]\label{B:lem:trace}
Let $X$ and a descent $(w_j)$ in $2^X$ be computable in $Z$.
Uniformly in these data there is a $Z$-computable enumeration on
input $n$ issuing at most $2^n$ numbers. In the ambient structure
there exists a single descent $(x_n)$ in $X$ such that $x_n$
appears on the list for $n$.
\end{lem}
\begin{proof}

Use the two moves on pairs $(j,i)$ in the proof of
Theorem~\ref{S:th:trace}. The common-prefix argument there uses
only that the words descend in a binary power. In the ambient
structure, arithmetical comprehension gives the actual infinite
sequence of correct moves. Its successive exponents are strictly
decreasing in $X$. To enumerate, run all $2^n$ histories of length
$n$ in parallel with oracle $Z$. Generate a jump to a later word
only after finding its least witness, and generate a move within
the current word as soon as the next entry exists. Issue the final
exponent for every completed history with a defined entry. The true
one contributes the $n$-th term, and no history contributes twice.
\end{proof}

The order $X$ just constructed belongs to $\cS$. If a descent in
$2^X$ belonged to $\cS$, choose $s$ computing it together with $X$.
Use Lemma~\ref{B:lem:trace} to obtain a ranked enumeration with initial
rank $\omega$. On input $n$ use successive new finite ranks
$2^n-1,\ldots,0$ for the successive answers. By Lemma~\ref{B:lem:lower}
some answer is at least $f(n)$ for each $n$. This violates
$\E_{b-2s}(Z_s)$. Hence $\WO(2^X)$ holds in $(M,\cS)$, while the
$\Delta^0_2(Y)$ descent in $X$ still has its arithmetic definition.
Freund's Lemma 4.1 yields failure of $\ST$.

\section{Limit patterns for general predilators}\label{B:sec:thread}

The proof of \cite[Theorem 3.6]{F} extracts a thread from a
counterexample in an $\omega$-model when $D(\omega^2)$
is genuinely well-founded. We work instead over
$\Base=\RCA+\ISI$, using the internal assertion
$\WO(D(\omega^2))$. The extra observation in the forward
construction is convexity of equivalence classes on a descending
tail. For the reverse construction we let the common length of
the comparisons change with the stage.

\subsection{Finite comparisons}

We recall exactly which results on predilators we need. A coded
predilator acts monotonically on finite orders and embeddings and
has natural finite supports. Its support condition says that a term
whose support lies in the range of an embedding comes from that
embedding. It extends to orders $A$ by terms $(\sigma,a)$ where
$a\subseteq A$ is finite and $\sigma$ is a full-support constructor,
called a trace element, of arity $|a|$. We include the arity in the
symbol $\sigma$. Write the arguments of the term in priority order
as $a^\sigma_i$ for $i<|a|$. Thus if $a$ in increasing order is
$(a_0,\ldots,a_{k-1})$, then $a^\sigma_i=a_{\pi_\sigma(i)}$ for
the permutation of \cite[Definition 2.6]{F}.

The following facts are proved over $\RCA$ in
\cite[Proposition 2.7, Definitions 2.8 and 2.10, Theorem 2.11,
Lemma 2.12]{F}. In particular they apply to internal finite arities.
\begin{enumerate}
\item For the same constructor, compare the priority lists
lexicographically.
\item For distinct $\sigma,\tau$ there is a symmetric number
$p(\sigma,\tau)$ at most both arities. The first $p(\sigma,\tau)$
positions have the same relative order in the two permutations.
Compare the priority lists lexicographically up to that length.
In a tie the comparison is fixed by the two constructors alone.
\item For three distinct constructors,
\[
  p(\sigma,\rho)\ \ge\
           \min\{p(\sigma,\tau),p(\tau,\rho)\}.
\]
\end{enumerate}
All the finite comparison data are computable from $D$.

\begin{lem}[Tail stabilization]\label{B:lem:tail}
Suppose $(M,\cS)\models\Base$ and $D,A$ belong to the model. Assume
$\WO(D(\omega^2))$ and $\WO(A)$ there, and suppose there is a
coded descent in $D(A)$. There is a coded descending subsequence
$(\sigma_j,a_j)$ with distinct constructors. For each $i\in M$
some tail satisfies, whenever $j<k$ on that tail,
\begin{equation}\label{B:eq:tail}
  p(\sigma_j,\sigma_k)\ge i,\qquad
          a_j^{\sigma_j}(u)=a_k^{\sigma_k}(u)\quad (u<i).
\end{equation}
Here $a_j^{\sigma_j}(u)$ denotes the priority entry at $u$.
\end{lem}
\begin{proof}
No one trace element can occur unboundedly often, since that gives
a coded descent in a fixed finite lexicographic power of $A$.
Even for a nonstandard arity this is impossible by induction on
the length of an eventually constant prefix. An internally finite
list of trace elements likewise cannot cover a tail, by bounding
their last occurrences by $\Sigma^0_2$ bounding.
Successive search therefore gives the required coded subsequence.

Use $\Sigma^0_2$ induction on $i$ for the existence of the tail in
\eqref{B:eq:tail}. The assertion for zero holds. On a tail for $i$
put $j\sim k$ when $j=k$ or $p(\sigma_j,\sigma_k)>i$.
The minimum inequality makes this an equivalence relation.

\sect{Convexity}
Suppose $j<k<l$ with $j\sim l$ and $k$ outside their class. Both
comparisons involving $k$ then have common length exactly $i$.
They are decided by the constructors, since all first $i$ entries
agree. Realize the three lists now in $\omega^2$ with the same
first $i$ priority entries, placing these shared entries in increasing
order at $\omega,\omega\cdot2,\ldots,\omega\cdot i$. This is
possible because the relative orders of these positions agree.
The entries at position $i$ for $j$ and $l$ are in the same gap
of this list, since $p(\sigma_j,\sigma_l)>i$. Choose the former
strictly smaller than the latter there. All remaining arguments
can be inserted in their required order, leaving enough finite
space on both sides of any chosen position. Explicitly one may
space the two positions by more than the sum of the three arities
and leave that much room at the start of the gap. These choices
also work for $i=0$. The two comparisons involving $k$ still
make the terms strictly descend from $j$ through $k$ to $l$, but
the comparison of $j$ with $l$ has reversed. This contradicts
transitivity in $D(\omega^2)$.

\sect{A single class on a tail}
If no class contains a tail, successively search for a later member
outside the current class. This is a coded search, and convexity
ensures the selected terms are pairwise inequivalent. Place their
first $i$ arguments at the same anchors in $\omega^2$ as above
and insert the remaining arguments in the gaps, uniformly by finite
search. All pairwise comparisons have common length $i$ and keep
their sign. This would give a coded descent in $D(\omega^2)$
in the original model.

On the resulting single class, priority coordinate $i$ exists and
is nonincreasing by the comparison rule. It stabilizes by $\WO(A)$
in the original model. This gives \eqref{B:eq:tail} for $i+1$.
The induction assertion says that there exists a tail index
after which all the finite comparison tests pass. It is $\Sigma^0_2$
in the coded data. No sequence of choices of
tails has yet been formed.
\end{proof}

\subsection{Approximation to a sequence of constructors}

For convenience extend $p$ by $p(\sigma,\sigma)=|\sigma|$,
where $|\sigma|$ is the arity. The minimum inequality then
holds without a distinctness restriction, and a strict
difference before $p$ still determines the comparison.
\begin{defn}[Patterns and limit patterns]
A \emph{pattern} is a sequence of distinct trace elements
$(\tau_n)$ with
\begin{equation}\label{B:eq:tracepattern}
               p(\tau_n,\tau_m)\ge n+1\qquad(n<m).
\end{equation}
Consequently each $\tau_n$ has arity at least $n+1$.
The relative order of priority positions $0,\ldots,n$ in
$\tau_n$ persists in all later permutations. This defines a
linear order $L_\tau$ on the numbers. A \emph{limit pattern}
is a coded array eventually constant in each column whose limit
satisfies these requirements. Denote the assertion that one
exists by $\mathsf{Pat}(D)$. A limit embedding of $L_\tau$
in $A$ is likewise given by an array with pointwise limits,
which are required to respect all comparisons of $L_\tau$.
Neither limit has to exist as a set.

\end{defn}

For context, a pattern given as a set induces a thread in the
sense of \cite[Definition 3.5]{F}. Namely, write $D_L(B)$ for
the finite embeddings of $L\res n$ in $B$, compared in numerical
input order lexicographically, proper prefixes first. Then
\[
             D_{L_\tau}(B)\hookrightarrow D(\omega\cdot(1+B))
\]
naturally in $B$. For a word $u$ of length $n$ use constructor
$\tau_n$ and give priority positions $k<n$ the anchors at
offset zero of the blocks indexed by $u(k)$. Insert the remaining
arguments in their required gaps in order, as positive finite
offsets above the lower anchor, using the initial block if none
exists. First disagreements are preserved. In a prefix comparison
the shorter word has a finite offset at position $n$, below
the new anchor in the same gap for the longer word. The
comparison sees this position by \eqref{B:eq:tracepattern}.
The offsets are determined by the finite permutation, so the
maps commute with embeddings. In the next result we only have
a limit pattern, and no such coded family is assumed.

\begin{lem}[Moving priorities]\label{B:lem:moving}
In $\Base$, suppose a limit pattern for $D$ and a limit embedding
$e:L_\tau\to A$ are given. There is a coded well-order $C$
and a coded descent in
\[
                  D\big(\omega\cdot(1+C\cdot A)\big).
\]
\end{lem}
\begin{proof}
Let $\tau_{i,s}$ and $e_s(i)$ be the guesses at stage $s$.
Choose the largest $m_s\le s$ for which the first $m_s$
constructor guesses are distinct valid trace elements with
the required arities, obey \eqref{B:eq:tracepattern} on this
finite segment, and for which the first $m_s$ image guesses
are in $A$ in the relative order of the first $m_s$ priority
positions of the last constructor. The empty choice is allowed.
This is a finite test. When $m_s>0$, denote that last constructor
by $\sigma_s$. By $\Sigma^0_2$ bounding every fixed finite
initial diagram is eventually correct. Hence $m_s$ tends to
infinity.

For the transition from $s$ to $s+1$ put
\[
       d_s=\min\{m_s,m_{s+1},p(\sigma_s,\sigma_{s+1})\},
\]
using zero if either choice was empty. These depths also tend
to infinity. For fixed $k>0$, eventually both lengths are at
least $k$ and both finite diagrams contain the true
$\tau_{k-1}$. Each last constructor agrees in the sense of
$p$ with this common one through length $k$, so the minimum
inequality applies.

Form $C$ in blocks indexed by increasing $j$. Block $j$
contains $0$ and all $s+1$ such that
\begin{equation}\label{B:eq:paid}
    d_s\le j+1\quad\text{or}\quad e_s(j+1)\ne e_{s+1}(j+1).
\end{equation}
Within a block use reverse numerical order. Each block is
bounded by the two convergence statements. A descent in $C$
would eventually stay in a single block and is impossible.
Write $c_s(j)$ for the element of block $j$ with greatest
numerical entry at most $s$.

On a tail on which $d_s>0$ and $e_s(0)$ is fixed use the term
with constructor $\sigma_s$ and anchors
\[
             \big(e_s(j),c_s(j)\big),\qquad j<m_s,
\]
in the product $C\cdot A$, with $A$ the major coordinate.
Use offset zero at the anchors and insert the remaining
arguments in the additional $\omega$-blocks as above. The
stage test on the images makes each term valid. The start
of the tail is a single number parameter.

To compare consecutive terms, let $i$ be the first image
disagreement below $d_s$, or $d_s$ if there is none.
Then $1\le i\le d_s$. All anchors before $i-1$ agree by
\eqref{B:eq:paid}. At $i-1$ the major coordinate agrees and
the block entry strictly decreases, by the first alternative
of \eqref{B:eq:paid} when $i=d_s$ and the second otherwise.
This comparison occurs strictly before the common comparison
length. It gives the required coded descent, even when the
number of usable anchors drops at this transition.
\end{proof}

\begin{thm}[A test for arbitrary predilators]\label{B:th:reduce}
Over $\Base$, for each coded predilator $D$, the following are
equivalent.
\begin{enumerate}
\item $\Dil(D)$.
\item $\WO(D(\omega^2))$ and, for every limit pattern $\tau$
of $D$, no coded well-order $A$ admits a limit embedding of
$L_\tau$.
\end{enumerate}
\end{thm}
\begin{proof}
Products of two well-orders and sums of two well-orders
are well-ordered in $\RCA$, by eventual constancy of the
major coordinate or of the summand along a descent.
Thus Lemma~\ref{B:lem:moving} proves (i)$\Rightarrow$(ii).

For the converse apply Lemma~\ref{B:lem:tail} to any purported
counterexample. For each $n$ choose a tail index $j_n$ for
\eqref{B:eq:tail} at $i=n+1$ strictly above all those previously
chosen. This sequence is $\Delta^0_2$ in the given data.
Indeed, for a proposed index the tail assertion is $\Pi^0_1$.
Choose the least eligible index each time, using the jump
of the data. A finite record of choices, including the
rejections of smaller indices, has a $\Sigma^0_2$ definition.
Induction in $\Base$ gives such records at every length.
Uniqueness gives the complementary definition. Equivalently
one gets an approximation by using the stage jump and bounded
time, with defaults, since the finite part of the jump used
by an actual computation eventually settles.

The elements $\tau_n=\sigma_{j_n}$ give a limit pattern.
The priority entries at position $n$ in the corresponding
terms give a limit embedding in $A$. For any two entries,
a sufficiently late term simultaneously realizes their
true values and priorities by \eqref{B:eq:tail}. This contradicts
(ii).
\end{proof}

\begin{cor}[Collapse under failure of slow induction]\label{B:cor:collapse}
Over $\Base+\neg(\ST)$, for a predilator $D$,
\[
 \boxed{\quad\Dil(D)\quad\longleftrightarrow\quad
      \WO(D(\omega^2))\ \land\ \neg\mathsf{Pat}(D).\quad}
\]
The right-hand side is $\Pi^1_1$. Its implication to
$\Dil(D)$ holds already over $\Base$.
\end{cor}
\begin{proof}
The last assertion is Theorem~\ref{B:th:reduce}. If slow
induction fails, \cite[Lemma 4.1]{F} supplies a coded order
$X$ with $\WO(2^X)$ and a limit descent $(x_i)$ in $X$.
In the model of $\Delta^0_2$ sets, any pattern order embeds
in $\Q$ by successive insertion. The rationals in turn embed
in $2^X$ via finite nonempty subsets of the descent ordered
by the least differing index, using the dyadics in $(0,1)$.
Thus a limit pattern would give a limit embedding of its
order in the coded well-order $2^X$, contradicting
Theorem~\ref{B:th:reduce}. For clarity, $\Delta^0_2$ sets form
a model of $\RCA$ under $\ISI$. Convergent computations
in a jump are $\Sigma^0_2$ in the old data, by recording
the finitely many oracle answers. Total computations therefore
give $\Delta^0_2$ predicates. Conversely one searches the two
complementary definitions using the jump. This also establishes
$\Sigma^0_1$ induction in these predicates by $\ISI$.
Finally $\mathsf{Pat}(D)$ is existential in one array with
an arithmetic matrix.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:th:cons}]
Replace every positive occurrence of $\Dil(D)$ by the
right-hand side in Corollary~\ref{B:cor:collapse}, conjoining the
arithmetic predilator test. The resulting formula is equivalent
to the original in $\Wp$, and implies it in $\R$. It is
$\Pi^1_1$ after moving universal set quantifiers to the
front. For example, the disjunction of two universal set
sentences can be tested on every pair of sets. Only finite
Boolean operations and universal quantification are used.
By Corollary~\ref{B:cor:pi} the translated theorem of $\Wp$
is provable in $\R$. This proves the claim. A computable
index for a predilator can be handled by the arithmetic
definition of its graph, with totality included as necessary.
\end{proof}

\section{Open questions}

The final contradiction in the expansion uses a list of computably bounded
cardinality. In the preservation argument every trial may produce a
finite but arbitrarily large number of successors. Replacing a
pending rank by the natural sum of the ranks of its children would
not guarantee a drop. The monomials in Lemma~\ref{B:lem:frontier}
are what make that replacement legitimate. A closed-class step
costs one height, and the partition step costs two, including the
single application that provides the entire reservoir family.
This explains the choice of a nonstandard initial height. No
well-foundedness of the entire nonstandard term system is assumed.

For the structural characterization the induction used to
stabilize the tail is only $\ISI$. Thus over any extension of
$\Base$ the positive conservation result has a sufficient
condition. It suffices that the proposed stronger theory
together with failure of slow induction be $\Pi^1_1$-conservative
over the proposed weaker one. This leaves open how much induction the expansion itself requires.

\clearpage
\begin{openq}[Expansion with weaker induction]\label{q:exp}
Does every countable $(M,Y)$ satisfying $\mathsf I\Sigma_2(Y)$
admit a second-order part $\cS$ containing $Y$ such that
\[
  (M,\cS)\models\WKL+\RT+\ISI+\neg\ST?
\]
\end{openq}
Here we drop the definability requirement in Theorem~\ref{B:th:exp}
and weaken induction in both the hypothesis and the conclusion.

\begin{openq}[Bounding from totality]\label{q:tot}
Over $\RCA$, does $\Tot(\mathsf Q)$ alone imply $\BS$?
Does $\Tot(\mathsf S)$ alone imply $\BS$?
\end{openq}
The two search problems have the same Weihrauch degree, but their
formalizations depend on the finite information required in the promise.
By Proposition~\ref{S:prop:ww}, any countermodel must contain a
descent in the usual notation for $\omega^\omega$.

\begin{openq}[Descent as input]\label{q:des}
Given a linear order $A$ and a descent in $D_{\Q}(A)$, one must
produce a descent in $A$. What is the Weihrauch degree of this
problem? In particular, is it equivalent to $\mathsf Q$?
\end{openq}
In Proposition~\ref{S:prop:weihrauch} the input for $\mathsf Q$
already includes a convergent approximation to an embedding.
Lemma~\ref{S:lem:stable} uses $\WO(A)$, so it does not directly
produce such an approximation on the new input.

\end{document}